\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{fullpage,mathpazo,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[square,numbers]{natbib}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,allcolors=magenta,pdftitle={n\string^(1/4) Is Essentially Tight for Densest k-Subgraph Under a Gaussian Testing Hypothesis},pdfauthor={Nisarg Shah}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}{Hypothesis}
\crefname{hypothesis}{hypothesis}{hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\renewcommand{\ge}{\geqslant}
\renewcommand{\le}{\leqslant}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf{1}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\Ne}{\mathcal N}
\newcommand{\Var}{\operatorname{Var}}
\title{\textbf{\boldmath $n^{1/4}$ Is Essentially Tight for Densest $k$-Subgraph Under a Gaussian Testing Hypothesis}}
\author{Nisarg Shah\\University of Toronto}
\makeatletter
\let\@date\@empty
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Given a graph on $n$ vertices, we wish to select $k$ vertices inducing as many edges as possible. We derive hardness of approximation from a hypothesis that is not formulated for this problem: the working low-degree hypothesis of Choi, Patil, and Rinaldo for one-sided Gaussian testing, applied to a new instance of their model. This hypothesis rules out a polynomial-time factor $O(n^{1/4}/(\log n)^{3/4+\varepsilon})$ for every fixed $\varepsilon>0$, even on bipartite graphs with $k=\sqrt n$. Together with the algorithm of Bhaskara, Charikar, Chlamt\'a\v{c}, Feige, and Vijayaraghavan, it implies that the infimum of polynomial-time approximation exponents is $1/4$. Our reduction bounds the low-degree likelihood ratio for a Gaussian shift on pairs of disjoint random sets.

For every fixed $0<\varepsilon<1$, we unconditionally obtain a deterministic $O(n^{1/4+\varepsilon})$ approximation in time $n^{O(\log(2/\varepsilon))}$, reducing the dependence of the running-time exponent on inverse accuracy from linear to logarithmic. We also obtain factor $O((n/t)^{1/4})$ in time $2^{O(t)}$ for $t$ from order $\log n\log\log n$ to $n$, and factor $O(\sqrt k+(n/\log n)^{1/4})$ in polynomial time. Finally, when the graph contains a $k$-clique and $k$ is a fixed power of $n$, we prove a matching time lower bound for a classical branching algorithm under the Strongish Planted Clique Hypothesis.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}

How well can we approximate the largest number of edges induced by $k$ vertices of a graph? One regime illustrates the difficulty of this question. In a random graph on $n$ vertices with independent edge probability $(\log n)/\sqrt n$, even the densest $\lfloor\sqrt n\rfloor$ vertices induce only $O(\sqrt n\log n)$ edges with high probability, by the union bound in \Cref{lem:gap}. Suppose instead that some $\lfloor\sqrt n\rfloor$ vertices induce at least $n^{3/4}$ edges. An approximation algorithm with a sufficiently small factor would distinguish the two cases, even if it recovered very few of the vertices responsible for the extra edges. The ratio of these edge counts already has exponent $1/4$.

The same exponent appears in algorithms for \emph{Densest $k$-Subgraph}. For more than a decade, a central benchmark has been the algorithm of \citet{bccfv}. For every fixed $\varepsilon>0$, they achieve a factor $O(n^{1/4+\varepsilon})$ in time $n^{O(1/\varepsilon)}$ for all $k$. They also give an $O(n^{1/4})$ approximation in time $n^{O(\log n)}$. These results raise two related questions.
\begin{quote}
\emph{Can a polynomial-time algorithm achieve an exponent below $1/4$? How much time does it take to approach this exponent or to improve on it?}
\end{quote}

We give a conditional answer to the first question by constructing a testing problem in which the hidden set induces many more edges than any set of the same size under the null. The principal difficulty is to keep this gap large while preventing any low-degree polynomial from separating the two distributions in units of its standard deviation. Our assumption concerns Gaussian testing problems and is not formulated for Densest $k$-Subgraph. We address the second question by developing algorithms that use the same guesses about the optimum several times. For a clique optimum, we obtain matching upper and conditional lower bounds on running time.

\subsection{Our results}

Throughout, graphs are simple, unweighted, and undirected. For a graph $G$ on $n$ vertices and an integer $2\le k\le n$, write $\OPT$ for the largest number of edges induced by any $k$ vertices. A factor-$R$ algorithm returns exactly $k$ vertices inducing at least $\OPT/R$ edges. A randomized algorithm must meet this guarantee with probability at least $2/3$ on every input in its domain. Running times are worst-case bounds on all inputs, including those outside any promise. All logarithms without a subscript are natural unless specified otherwise. We write $L=\lceil\log_2 n\rceil$.

\paragraph{Hardness at the fourth root.}
Our first result assumes the working low-degree hypothesis of \citet{cpr} for one-sided Gaussian testing, stated as \Cref{hyp:gaussian} in \Cref{sec:gaussian}. It asserts that if the low-degree likelihood ratio of such a problem with $M$ observations has bounded second moment at degree $(\log M)^{1+\gamma}$ for some fixed $\gamma>0$, then no polynomial-time test achieves vanishing total error. We apply it to a problem with one Gaussian observation per vertex pair. A pair is shifted in mean precisely when the two random sets assigned to its endpoints are disjoint.

\begin{theorem}\label{thm:hard}
Assume \Cref{hyp:gaussian}. For every fixed $\varepsilon>0$, no randomized polynomial-time algorithm achieves an $O(n^{1/4}/(\log n)^{3/4+\varepsilon})$ approximation for Densest $k$-Subgraph, even on bipartite graphs with $k=\sqrt n$.
\end{theorem}

The hypothesis is needed only for the disjointness priors of \Cref{sec:prior}, and the conclusion also holds for algorithms whose guarantee holds only in expectation. The reduction underlying this theorem is unconditional. An algorithm contradicting the conclusion would give an explicit sequence of Gaussian testing problems for which a deterministic polynomial-time test succeeds even though the squared norm of the low-degree likelihood ratio tends to one. The use of the hypothesis for the disjointness prior is important. This prior belongs to the independent vertex-mark model of \citet{cpr} and differs from the particular examples they analyze.

Together with the algorithm of \citet{bccfv}, \Cref{thm:hard} implies that the infimum of polynomial-time approximation exponents is $1/4$ under this hypothesis. The distinction between an infimum and a minimum matters. These bounds are consistent both with a polynomial-time $o(n^{1/4})$ approximation and with the impossibility of a polynomial-time $O(n^{1/4})$ approximation for all $k$.

For each fixed improvement in the exponent, a modified prior controls the likelihood ratio even at polynomial degree. By \Cref{cor:poly}, for fixed $0<\varepsilon<1/4$ and $0<a<2\varepsilon$, a polynomial-time $O(n^{1/4-\varepsilon})$ approximation would give a polynomial-time test for a Gaussian testing problem whose low-degree likelihood ratio at degree $\lfloor n^a\rfloor$ has squared norm $1+o(1)$. For comparison, \Cref{thm:long} below achieves factor $O(n^{1/4-\varepsilon})$ in time $2^{O(n^{4\varepsilon})}$.

\paragraph{Approaching the fourth root in polynomial time.}
We obtain the following guarantees without any assumption. All implicit constants in \Cref{thm:short,thm:long} are absolute.

\begin{theorem}\label{thm:short}
For all integers $1\le C,u\le L$, Densest $k$-Subgraph admits a deterministic polynomial-space $O((n/(CL))^{1/4}n^{1/u})$ approximation in time $n^{O(C+\log(2u))}$.
\end{theorem}

For fixed $0<\varepsilon<1$, setting $C=1$ and $u=\min\{L,\lceil 1/\varepsilon\rceil\}$ gives the first row of \Cref{tab:trade}. The improvement at fixed $\varepsilon$ concerns the exponent of the running time. Applying the earlier result with accuracy parameter $\varepsilon/2$ already absorbs the logarithmic saving in the approximation factor.

\paragraph{Crossing the fourth root with more time.}

\begin{theorem}\label{thm:long}
For every integer $t$ with $\max(1,\lceil L\log_2 L\rceil)\le t\le n$, Densest $k$-Subgraph admits a deterministic polynomial-space $O((n/t)^{1/4})$ approximation in time $2^{O(t)}$.
\end{theorem}

\Cref{tab:trade} illustrates this tradeoff. Its second row gives a factor $o(n^{1/4})$ with a running-time exponent only logarithmic in $\log n$. At the time bound $n^{O(\log n)}$ of the third row, our approximation improves on the $O(n^{1/4})$ guarantee of \citet{bccfv} by a factor $\sqrt L$.

\begin{table}[t]
\centering
\begin{tabular}{lll}
\toprule
Approximation factor & Deterministic time & Parameter choice\\
\midrule
$O(n^{1/4+\varepsilon}/L^{1/4})$ & $n^{O(\log(2/\varepsilon))}$ & Fixed $0<\varepsilon<1$\\
$O((n/(L\log L))^{1/4})$ & $n^{O(\log L)}$ & $t=\lceil L\log_2 L\rceil$\\
$O(n^{1/4}/\sqrt L)$ & $n^{O(L)}$ & $t=L^2$\\
$O(n^{1/4-\delta})$ & $2^{O(n^{4\delta})}$ & Fixed $0<\delta\le1/4$\\
\bottomrule
\end{tabular}
\caption{Consequences of \Cref{thm:short,thm:long} for all $k$ and sufficiently large $n$. The last row uses $t=\lceil n^{4\delta}\rceil$.}\label{tab:trade}
\end{table}

\paragraph{A common budget for the upper and lower bounds.}
The next theorem gives a polynomial-time guarantee that depends on the budget.

\begin{theorem}\label{thm:budget}
There is a deterministic polynomial-time $O(\sqrt k+(n/\log n)^{1/4})$ approximation for Densest $k$-Subgraph.
\end{theorem}

More precisely, if $D=\OPT/k>0$ and $r=(n/L)^{1/4}$, the approximation factor of this algorithm is
\[
 O\!\left(\max\left\{1,\min\left\{D,\max\left\{r,k/D\right\}\right\}\right\}\right).
\]
The algorithm uses neither the value of the optimum nor a promise on $k$. For every $k=o(\sqrt n)$ the factor is $o(n^{1/4})$. At $k=\sqrt n$, even on the bipartite instances in \Cref{thm:hard}, this algorithm attains exponent $1/4$ in polynomial time. The upper and conditional lower bounds on this class differ by a factor $O((\log n)^{3/4+\varepsilon})$ for every fixed $\varepsilon>0$.

\paragraph{How much easier is a clique?}
When a $k$-clique exists, the goal is to find a $k$-set inducing at least a $1/R$ fraction of the possible edges. The branching argument of \citet{fs}, with a variable degree threshold as suggested by \citet{man}, gives the following upper bound. We include its proof in \Cref{sec:clique}.

\begin{proposition}\label{prop:clique}
For $2\le R\le k$, a deterministic algorithm achieves factor $R$ under the clique promise in time $n^{O(1+\log(n/k)/\log R)}$.
\end{proposition}

We prove a matching lower bound under the Strongish Planted Clique Hypothesis (SPCH) of \citet{mrs}, which asserts that detecting a planted clique of a certain polynomial size requires quasipolynomial time.

\begin{theorem}\label{thm:clique}
Assume SPCH. Fix a rational $0<a<1$ and let $k=\lfloor n^a\rfloor$. Let $g(n)\ge1$ be a nondecreasing integer-valued function computable in time polynomial in $n$ with $g(n)=o(\log n)$. Even when a $k$-clique exists, no randomized algorithm running in time $n^{o(\log n/g(n))}$ achieves factor $2^{g(n)}$.
\end{theorem}

For the polynomial-time exclusion alone, monotonicity of $g$ is unnecessary. For example, take $g(n)=\lceil L/\lceil\log_2 L\rceil\rceil$ for large $n$. A nondecreasing choice of the same order is obtained by taking the running maximum. The factor is $n^{\Theta(1/\log\log n)}$ and the matching running-time exponent is of order $\log\log n$. At $k=\lfloor\sqrt n\rfloor$ the clique promise allows every fixed positive approximation exponent in polynomial time, while \Cref{thm:hard} conditionally rules out every fixed exponent below $1/4$ in the unrestricted problem. The two conclusions use different hypotheses.

\paragraph{An implication for learning.}
In \Cref{sec:ranges} we study exact recovery of $m$ active sensors among $m^2$ when a $1/\sqrt m$ fraction of the reports give the range of the active readings. An $O(n^{1/4-\varepsilon})$ polynomial-time approximation would give an efficient learner with $O(m^{2-2\varepsilon})$ samples for $0<\varepsilon<1/4$. We prove a tight threshold of order $m^{3/2}\log m$ for unrestricted sample complexity and an upper bound of $O(m^2)$ samples in polynomial time. The latter scale is necessary and sufficient for polynomially many variance-sensitive statistical queries, including queries on blocks of up to $m/8$ samples. This application is independent of both hardness assumptions.

\subsection{Our techniques}

\paragraph{Turning Gaussian observations into a graph.}
The hidden set in the reduction consists of vertices with unusually small random sets. They are much more likely than typical vertices to form disjoint pairs. Thresholding their observations at a suitable multiple of the mean shift produces a graph with a dense subgraph on this hidden set. To control the likelihood ratio, we need an upper bound on the probability of simultaneous disjointness for \emph{every} small graph of pairs. The bound charges once for each edge and once for each incident vertex. For the larger graphs in the expansion, we also use the total degree constraint on the Hermite polynomials. This last step controls the logarithmic loss in \Cref{thm:hard}.

\paragraph{Using a guess more than once.}
Our algorithms build on the local rounding and the alternation of expansions and neighborhood restrictions in \citet{bccfv}. An expansion moves weight along graph edges. A restriction keeps only vertices adjacent to some guessed vertex of a putative dense set. An expansion may put too much mass outside that set, and each restriction costs time to enumerate the guesses. We address the two difficulties in different ways at different time scales.

For smaller time bounds, we combine two continuations from the same vector by multiplying the resulting weights coordinatewise. We use one continuation to identify vertices that would make the total mass of the product too large, and exclude them partway through the other continuation. A two-step walk estimate bounds the resulting loss on the dense set at each possible meeting vertex. Combining the two continuations squares a normalized measure of progress. This lets us halve the number of guesses at successive stages, down to one.

For larger time bounds, we store a vector for each \emph{set} of guesses. Several orders of choosing the same guesses contribute to this vector. We take a maximum over possible last guesses and analyze a walk for which, with high probability, there is only one possible last guess among those in the set. When a union of guessed neighborhoods can be as large as the target set, both algorithms use a separate search. The same search gives \Cref{thm:budget} with just two guessed neighborhoods.

\subsection{Related work}

\paragraph{Evidence for hardness at the fourth root.}
\citet{bccfv} identify the problem of distinguishing a random graph from one with a planted dense subgraph just below the log-density threshold as a barrier to an $n^{1/4-\varepsilon}$ approximation. For every fixed $\varepsilon>0$, \citet{jprx} obtain an integrality gap of at least $n^{1/4-\varepsilon}$ for a Sum-of-Squares relaxation of degree $n^{\delta}$ at $k=\sqrt n$, where $\delta>0$ depends on $\varepsilon$ and the vertex count is $k(1+o(1))$ in pseudoexpectation. \citet{dmw} determine the threshold for detecting a planted dense subgraph in a random graph by low-degree polynomials, including the log-density regime. These results concern the planted dense subgraph problem itself or a restricted class of algorithms. Our hypothesis concerns a Gaussian testing problem with independent vertex marks and is not formulated for dense subgraphs. Its scope deserves care in light of counterexamples to general low-degree principles \citep{mao}.

\paragraph{Other hardness results.}
Under Almost-ETH, \citet{man} rules out deterministic polynomial-time $2^{(\log n)^{1-\varepsilon}}$-approximations for every fixed $0<\varepsilon<1$. \citet{aam} derive hardness from average-case assumptions including planted clique. \citet{bks} sketch polynomial-factor hardness from a random constraint satisfaction hypothesis with growing parameters. \citet{rashkovits} gives a constant-factor hardness reduction from a weighted cut gap. Our conclusion relies on a particular Gaussian hypothesis and gives no NP-hardness result.

\paragraph{Algorithms.}
For a quantitative comparison, \citet{bccfv} also obtain a randomized $\widetilde O(n^{(1-\zeta)/4})$ approximation in time $2^{O(n^{6\zeta})}$, together with a sharper bound that depends on $k$. For instance, at $k=n^{5/8}$, using their parameter $1/5$ gives approximation exponent $(5/8)(3/8)(4/5)=3/16$ and running time $2^{\widetilde O(n^{2/5})}$ since $(1/4)/(1/4+3/8)=2/5$. Our bound for exponent $3/16$ is $2^{O(n^{1/4})}$ for every $k$. This comparison concerns upper bounds.

\paragraph{The clique promise.}
The branching method and its flexibility in the density threshold are discussed by \citet{man}. \citet{aam} obtain the pair of exponents $2/3$ for $\log R$ and $1/3$ for the running-time exponent, both measured as powers of $\log n$, when the planted size and the target budget have exponent $1/3$. \citet{mrs} exclude an $o(k)$ approximation in time $f(k)\operatorname{poly}(n)$ under SPCH, a statement across budgets. Our lower bound applies separately at every fixed polynomial budget. We combine a graph power and vertex replication as in \citet{aam} with the complete bipartite homomorphism count used by \citet{man}. A single event in the base graph, the absence of a large balanced complete bipartite subgraph, controls all target sets even for powers longer than the square root of the logarithm of the base size.

\section{Hardness from one-sided Gaussian testing}\label{sec:gaussian}

We first isolate the unproved premise. The low-degree calculation and the reduction to a deterministic test will both be unconditional.

\subsection{The hypothesis and the reduction}

There are $M=\binom n2$ real observations, indexed by unordered pairs from $[n]=\{1,\ldots,n\}$. Under the null law $Q$, they are independent standard Gaussians. Under the alternative $P$, draw a hidden support $S$ of pairs and observe
\[
 Y_{ij}=\mu\one[\{i,j\}\in S]+Z_{ij},\qquad Z_{ij}\stackrel{\mathrm{iid}}{\sim}\mathcal N(0,1),
\]
where $Z$ is independent of $S$ and $\mu>0$. The shift and the support law may depend on the dimension. We consider a support generated by independent uniform vertex marks, with membership of each pair determined by the same symmetric function of its two marks. This is an instance of the random-size construction for the Gaussian model of \citet{cpr}.

\begin{hypothesis}[Working low-degree hypothesis for Gaussian graphs]\label{hyp:gaussian}
Consider a sequence of the preceding tests. Let $\mathcal L=dP/dQ$ and let $\mathcal L^{\le D}$ be its orthogonal projection in $L_2(Q)$ onto polynomials of total degree at most $D$. If $\E_Q[(\mathcal L^{\le D})^2]=O(1)$ for some $D\ge(\log M)^{1+\gamma}$ with fixed $\gamma>0$, then there is no polynomial-time test whose sum of false positive and false negative probabilities tends to zero.
\end{hypothesis}

\Cref{hyp:gaussian} is the working low-degree hypothesis of \citet{cpr} at the level of their Gaussian model. The hypothesis is needed only for the priors defined in \Cref{sec:prior}, for which $\mu$ grows with $n$. A version confined to the particular examples analyzed later in their paper or to bounded shifts would not suffice. \citet{mao} disproves a more general polynomial-time low-degree conjecture. \citet{cpr} explain why the usual embedding of that counterexample into the positive-shift model does not give a counterexample to the hypothesis used here.

\begin{proposition}\label{thm:transfer}
For every fixed rational $\gamma>0$ there is a sequence of Gaussian graph testing problems as above with $\E_Q[(\mathcal L^{\le D})^2]=1+o(1)$ at $D=\lceil(\log M)^{1+\gamma}\rceil$. A randomized polynomial-time approximation for Densest $k$-Subgraph with factor $o(n^{1/4}/(\log n)^{3/4+\gamma})$, even just for $k=\lfloor\sqrt n\rfloor$, gives a deterministic polynomial-time test with vanishing total error for this sequence. The same holds for an approximation guarantee in expectation.
\end{proposition}

\begin{proof}[Proof of \Cref{thm:hard} assuming \Cref{thm:transfer}]
Choose a rational $0<\gamma<\varepsilon$. Since $(\log n)^{\gamma-\varepsilon}=o(1)$, the factor in \Cref{thm:hard} meets the little-oh requirement in \Cref{thm:transfer}. For the bipartite restriction, write $m=\lfloor\sqrt n\rfloor$ and make two copies of the graph's vertex set. Put both cross edges $u_Lv_R,v_Lu_R$ for every original edge $uv$. Pad with isolated vertices to $n'=4m^2$ and prescribe budget $2m=\sqrt{n'}$. For large enough $n$, $2n\le4m^2$.

The two copies of an optimal $m$-set span $2\OPT$ edges. Given any solution with $e$ edges, ignore the padding and merge duplicate vertices to get at most $2m$ original vertices spanning at least $e/2$ edges. Pad or repeatedly delete a vertex of minimum degree to reach size $m$. Each deletion from $s$ vertices preserves at least a fraction $(s-2)/s$ of the edges, so the total fraction retained is at least $m(m-1)/(2m(2m-1))\ge1/6$ for $m\ge2$. Since $n'=\Theta(n)$, this changes the approximation factor by at most a constant. The argument holds pointwise, hence also in expectation. Now \Cref{thm:transfer} contradicts \Cref{hyp:gaussian}.
\end{proof}

\subsection{Testing for a shift on disjoint sets}\label{sec:prior}
Fix $\gamma>0$ as in \Cref{thm:transfer} and put $D=\lceil(\log M)^{1+\gamma}\rceil$. Let $m=\lfloor\sqrt n\rfloor$ and let $H_j=\sum_{\ell=1}^j1/\ell$. Write $h=H_m$ and $b=H_{\lfloor h\rfloor}$. Thus $h=\log m+O(1)$ and $b=\log\log m+O(1)$. For sufficiently large $m$ put
\[
 \lambda=h/4+(\gamma-3/8)b,\qquad t=\sqrt{2h-3b},\qquad \mu=t/2,\qquad d=\lceil m^8\lambda\rceil .
\]
The harmonic sums make $t^2$ rational. Finitely many smaller sizes have no bearing on the theorem.

Independently for each vertex $i$, draw a uniform real $A_i\in[0,m]$ and put $u_i=1+A_i/h$. Conditional on these numbers, choose a random set $B_i\subseteq[d]$ by including each element independently with probability $p_i=m^{-4}u_i$. These choices are independent across vertices. Set $S=\{\{i,j\}:i<j,\ B_i\cap B_j=\varnothing\}$. Only the observations $Y$ are visible to the test. Each pair's membership is the same symmetric function of its two vertex marks. Formally, one uniform real per vertex suffices. After rescaling to $[0,1]$, partition its binary digits into $d+1$ disjoint infinite subsequences to obtain independent uniform reals. Use one for $A_i/m$ and the rest for the inclusion comparisons. Equivalently, the finite law of $B_i$ is the pushforward of a single uniform variable under a partition into intervals of the corresponding masses. The number of observations and the indexing by pairs are exactly as in the Gaussian model of \citet{cpr}.

The choice of scales can be seen from $u_i$ near one. Two such sets are disjoint with probability of order $e^{-\lambda}$ when $A_i,A_j$ are bounded. Thresholding the shifted Gaussian at $t$ then adds an edge with probability of order $m^{-1/4}(\log m)^{-1/8}$. The likelihood calculation must control all patterns, including those in which many pairs share a vertex.

\begin{lemma}\label{lem:pattern}
Let $F$ be a nonempty set of $r\le D$ distinct pairs on $v$ incident vertices. For an absolute $C$ and all sufficiently large $m$, $\Pr(F\subseteq S)\le 2e^{-\lambda r}(C/m)^v$.
\end{lemma}
\begin{proof}
Fix all the $u_i$. For a given element of $[d]$ and pair $\{i,j\}\in F$, the chance both sets contain the element is $p_i p_j$. Two distinct pairs jointly containing it require at least three independent inclusions. Since all $p_i\le2m^{-3}$, the first two inclusion--exclusion terms bound the probability of no such common element at this position by
\[
1-\sum_{\{i,j\}\in F}p_i p_j+\binom r2(2m^{-3})^3.
\]
Taking the $d$th power and using $1+x\le e^x$ bounds the conditional probability by
\[
 \exp\left(-\lambda\sum_{\{i,j\}\in F}u_i u_j+O(dD^2m^{-9})\right).
\]
The error in the exponent is $o(1)$ uniformly, since $D$ is polylogarithmic and $d=O(m^8\log m)$. For the incident vertex set $V(F)$ we have
\[
 \sum_{\{i,j\}\in F}u_i u_j\ge r+\sum_{i\in V(F)}(u_i-1)
\]
because all $u_i\ge1$ and every incident vertex has degree at least one. Finally $\E e^{-\lambda(u_i-1)}=m^{-1}\int_0^m e^{-\lambda a/h}\,da\le5/m$ since $\lambda/h\ge1/5$ for large $m$. Independence proves the claim.
\end{proof}

\begin{lemma}\label{lem:ld}
At $D=\lceil(\log M)^{1+\gamma}\rceil$, the projected likelihood ratio satisfies $\E_Q[(\mathcal L^{\le D})^2]=1+o(1)$.
\end{lemma}
\begin{proof}
We keep track of total degree, since one Gaussian coordinate can use a substantial part of the degree budget. For a standard Gaussian $Z$ let $H_j^*(x)$ be the Hermite polynomial specified by $e^{zx-z^2/2}=\sum_{j\ge0}H_j^*(x)z^j/j!$. The polynomials are monic of degree $j$. Taking the expectation of the product of two such generating functions at $Z$ gives $e^{zw}$ for parameters $z,w$. Comparing derivatives at zero yields $\E[H_i^*(Z)H_j^*(Z)]=\one[i=j]j!$. Similarly, $\E H_j^*(Z+\mu)=\mu^j$. These identities use the Gaussian moment generating function, with differentiation justified by finite exponential moments.

Products of the normalized polynomials $H_j^*/\sqrt{j!}$ over the coordinates, with total degree at most $D$, are an orthonormal basis of this polynomial space by independence and monicity. For a product with positive degrees $j_e$ on exactly the pairs in $F$, the coefficient of $\mathcal L$ equals its expectation under $P$. It is
\[
\Pr(F\subseteq S)\prod_{e\in F}\frac{\mu^{j_e}}{\sqrt{j_e!}} .
\]
Thus, grouping by $r=|F|$,
\begin{align*}
\E_Q[(\mathcal L^{\le D})^2]-1&=\sum_{r=1}^{D} B_r\sum_{|F|=r}\Pr(F\subseteq S)^2,\\
 B_r&=\sum_{\substack{j_1,\ldots,j_r\ge1\\j_1+\cdots+j_r\le D}}
 \prod_{\ell=1}^r\frac{\mu^{2j_\ell}}{j_\ell!}.
\end{align*}
This groups the terms of the Gaussian overlap formula of \citet{cpr} by their support. For any $0<x\le1$, $B_r\le x^{-D}(e^{x\mu^2}-1)^r$. Indeed, multiply the terms by $x^{j_1+\cdots+j_r-D}\ge1$ before dropping the total degree constraint.

For fixed $r,v$, the number of choices of $F$ is at most $n^v v^{2r}/r!$. By \Cref{lem:pattern}, $n/m^2\le4$, $v\le2r$ and $r!\ge(r/e)^r$, the contribution at $r$ is at most
\[
 B_r\sum_{v=2}^{2r}4(C^2 n/m^2)^v\frac{v^{2r}}{r!}e^{-2\lambda r}
 \le x^{-D}\left(C_1 r e^{x\mu^2-2\lambda}\right)^r
\]
for an absolute $C_1$. We use two values of $x$.

For $r\le10D/h$, take $x=1$. Since $\mu^2-2\lambda=-2\gamma b$, the base is at most $10 C_1 (D/h)e^{-2\gamma b}=O((\log m)^{-\gamma})$. Summing this geometric bound over all such $r$ gives $o(1)$.

For $r>10D/h$, take $x=1/2$. Now $\mu^2/2-2\lambda=-h/4+(3/8-2\gamma)b$. Since $\log(C_1D)=O(\log\log m)$ and $b=O(\log\log m)$, the base is at most $e^{-h/5}$ for all large $m$. The total from this range is at most $D2^D e^{-2D}=o(1)$, as required.
\end{proof}

\subsection{The graph obtained by thresholding}
Join $i,j$ if $Y_{ij}>t$. Omit the pair $\{1,2\}$ throughout, reserving that observation for the final implementation. Let $q_0$ and $q_1$ be the tail probabilities at $t$ for an unshifted and a shifted observation. For a standard Gaussian $Z$ and $x\ge1$, $\Pr(Z>x)=\Theta(e^{-x^2/2}/x)$, by integrating over $[x,x+1/x]$ for the lower bound and multiplying the integrand by $z/x$ on $[x,\infty)$ for the upper bound. Since the two standardized thresholds are $t$ and $t/2$, we obtain
\begin{equation}\label{eq:tails}
q_0=\Theta(m^{-1}\log m),\qquad
q_1=\Theta(m^{-1/4}(\log m)^{-1/8}),\qquad
e^{-\lambda}=\Theta(m^{-1/4}(\log m)^{3/8-\gamma}).
\end{equation}
Indeed $t^2/2=h-3b/2$ and $t^2/8=h/4-3b/8$. The normal tail prefactor contributes $(\log m)^{-1/2}$ in both cases.

\begin{lemma}\label{lem:gap}
With probability $1-o(1)$ under the null, every $m$ vertices span at most $C_2m\log m$ edges for an absolute $C_2$. With probability $1-o(1)$ under the alternative, some $m$ vertices span $\Omega(m^{3/2}(\log m)^{1/4-\gamma})$ edges.
\end{lemma}
\begin{proof}
Under the null the count for a fixed set is dominated by a binomial variable with mean at most $C_3m\log m$, by~\Cref{eq:tails}. The exponential moment bound $\E 2^X\le\exp(\E X)$ for a sum of independent indicators gives failure probability at most $\exp((C_3-C_2\log 2)m\log m)$. Choose $C_2$ sufficiently large for a union bound over at most $(en/m)^m$ sets.

Under the alternative consider $W=\{i:A_i\le 1/2\}$. Its size has mean $n/(2m)$ and belongs to $[m/3,2m/3]$ with probability $1-o(1)$ by a Chernoff bound. Condition on all $A_i$ satisfying this size bound. For $i,j\in W$,
\[
 \Pr(B_i\cap B_j=\varnothing\mid (A_\ell)_\ell)
 =(1-p_i p_j)^d\ge c_0 e^{-\lambda}
\]
for an absolute $c_0>0$ and all large $m$. In fact $dp_i p_j\le(\lambda+m^{-8})(1+1/(2h))^2\le\lambda+O(1)$ and $d(p_i p_j)^2=o(1)$. The bound follows from $\log(1-x)\ge-x-2x^2$ for $0\le x\le1/2$.

The conditional mean of the number of pairs of $S$ in $W$, excluding $\{1,2\}$, is $\Omega(m^2 e^{-\lambda})$. Its variance is $O(m^3)$ because indicators on disjoint pairs are independent and there are only $O(m^3)$ ordered pairs of intersecting pairs. Since $m^4e^{-2\lambda}\gg m^3$, Chebyshev's inequality gives $\Omega(m^2 e^{-\lambda})$ such pairs with probability $1-o(1)$. Conditional on the sets $B_i$ as well, each of these pairs is kept independently with probability $q_1$. A Chernoff bound and~\Cref{eq:tails} give $\Omega(m^2e^{-\lambda}q_1)=\Omega(m^{3/2}(\log m)^{1/4-\gamma})$ edges. Pad $W$ arbitrarily to size $m$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:transfer}]
\Cref{lem:ld} supplies the low-degree bound. Run the approximation independently $\lceil\log_2 m\rceil$ times, accepting the alternative if any feasible answer has more than $C_4 m\lceil\log_2 m\rceil$ induced edges, where $C_4>C_2$ is a fixed integer. Infeasible answers are discarded. Under the null, \Cref{lem:gap} rules out acceptance with probability $1-o(1)$. Under the alternative, the ratio of the guaranteed optimum in that lemma to the acceptance threshold is at least a constant times
\[
 \frac{\sqrt m}{(\log m)^{3/4+\gamma}}
 =\Theta\left(\frac{n^{1/4}}{(\log n)^{3/4+\gamma}}\right).
\]
Thus a successful call suffices for large $n$, and the sum of the two errors tends to zero.

The conclusion also applies to approximations guaranteed only in expectation. A feasible output of expected value at least $\mathrm{OPT}/R$ reaches $\mathrm{OPT}/(2R)$ with probability at least $1/(2R)$ when $\mathrm{OPT}>0$, since its value never exceeds $\mathrm{OPT}$. The extra factor two does not affect the little-oh condition, and $n$ independent calls suffice for amplification.

\paragraph{Deterministic test and precision.}
To make the test deterministic, take a polynomial upper bound $B$ on the number of random bits in all calls, including amplification. The unused observation $Y_{12}$ yields these bits deterministically. Use the first $B$ binary digits of the fractional part of $m^2Y_{12}$. Given the latent sets and all other observations, $Y_{12}$ is a variance-one Gaussian with one of two possible means. The null case has mean zero. For either density $f$, the $L_1$ distance to its piecewise average on a grid of mesh $m^{-2}$ is at most $m^{-2}\int |f'(x)|\,dx=O(m^{-2})$. Indeed the oscillation on each interval is bounded by the integral of $|f'|$ there. Under the averaged density the fractional part is exactly uniform. Thus even conditional on all the graph data the string differs in total variation from independent fair bits by $O(m^{-2})$.

Only polynomially many bits of precision are required. For example, abort with an arbitrary decision if any observed magnitude exceeds $m$, an event of probability $o(1)$ under both laws by Gaussian tails. Round observations to $B+\lceil30\log_2 m\rceil$ fractional bits. The threshold comparisons change with probability $o(1)$ by bounded Gaussian densities and a union bound over $O(m^4)$ pairs. For the seed, there are $O(m^3 2^B)$ boundaries for the chosen string on $[-m,m]$. The probability of being within the rounding error of any boundary is $O(m^{-27})$ by the same density bound. Comparisons to $t$ for nonnegative rounded observations can use the rational number $t^2$ exactly. All harmonic sums used here have polynomial bit length, for instance by using denominator $m!$. This yields a deterministic polynomial-time test with vanishing total error, as required.
\end{proof}

\subsection{Polynomial degrees for fixed exponent improvements}
For each fixed improvement in the exponent, a different choice of prior keeps the likelihood ratio under control even at polynomial degrees.

\begin{corollary}\label{cor:poly}
Fix $0<\varepsilon<1/4$ and $0<a<2\varepsilon$. A randomized polynomial-time $O(n^{1/4-\varepsilon})$ approximation for Densest $k$-Subgraph gives a deterministic polynomial-time test with vanishing total error on a sequence of Gaussian graph instances with $\E_Q[(\mathcal L^{\le D})^2]=1+o(1)$ for $D=\lfloor n^a\rfloor$.
\end{corollary}
\begin{proof}
Choose a rational $\alpha$ with $a<\alpha<2\varepsilon$. In the construction of \Cref{sec:prior} retain $h,b,t,\mu$ and the $u_i$, but put
\[
 \lambda=(1/4+\alpha)h-3b/8,\qquad d=\lceil m^{12}\lambda\rceil,\qquad p_i=m^{-6}u_i .
\]
The proof of \Cref{lem:pattern} is unchanged except that $p_i\le 2m^{-5}$ and the exponent error becomes $O(dD^2m^{-15})=O(m^{4a-3}\log m)=o(1)$. Since $\mu^2-2\lambda=-2\alpha h$, taking $x=1$ throughout \Cref{lem:ld} gives a geometric bound of base $O(Dm^{-2\alpha})=o(1)$.

For the set $W$ of \Cref{lem:gap}, condition on its size being in the stated range and on the marks $A_i$. The probability for one pair is still $\Theta(e^{-\lambda})$. For two different pairs the conditional probability of both belonging to the support is at most $2e^{-2\lambda}$ by the conditional inclusion--exclusion bound of \Cref{lem:pattern} before integration. Hence the support count in $W$ has variance at most $O(m^2e^{-\lambda}+m^3e^{-2\lambda})=o(m^4e^{-2\lambda})$, since $m^2 e^{-\lambda}$ diverges. Thresholding retains $\Omega(m^2e^{-\lambda}q_1)=\Omega(m^{3/2-\alpha}(\log m)^{1/4})$ edges with probability $1-o(1)$, by the same concentration arguments. The null bound remains $O(m\log m)$. Their ratio is $\Omega(n^{1/4-\alpha/2}/(\log n)^{3/4})$, which dominates $n^{1/4-\varepsilon}$ because $\alpha<2\varepsilon$. Apply the test of \Cref{thm:transfer}.
\end{proof}

\section{From local density to approximation}\label{sec:common}

We next turn to algorithms. We first describe the common ingredients of \Cref{thm:short,thm:long,thm:budget}. The search takes an integer density threshold $\rho$ and either finds a small set inducing many edges or bounds the minimum degree of any small induced subgraph. We explain how to use such a search, then give the tests and the walk used to implement it.

\subsection{Returning exactly \texorpdfstring{$k$}{k} vertices}

Fix $1\le\rho\le n$. A \emph{local success} is a nonempty set of at most $2k$ vertices inducing at least $\rho/4$ edges per vertex. Isolated vertices may always be dropped. A search works in the current graph, which starts at the input and keeps any deleted vertices as isolated vertices. We seek an implication of the following form for a specified bound $B(\rho)$.
\begin{quote}
If the search fails in the current graph, every set of at most $k$ vertices in that graph induces at most $k B(\rho)$ edges.
\end{quote}

\begin{lemma}\label{lem:collect}
Given such a search, a trial at $\rho$ using at most $k$ searches and polynomial additional time either returns a $k$-set inducing $\Omega(\rho k)$ edges or certifies $\OPT/k\le B(\rho)+O(\rho)$. In particular, if $B(\rho)=O(\rho R)$ uniformly for all $\rho$ and some $R\ge1$, there is an $O(R)$ approximation using a polynomial number of searches.
\end{lemma}
\begin{proof}
Accumulate disjoint local successes in a set $U$, isolating each of them before continuing the search. If $k\le|U|<3k$, there are at least $\rho |U|/4$ edges inside $U$. Repeated minimum-degree deletion to size $k$ preserves at least the fraction $k(k-1)/(|U|(|U|-1))\ge1/15$. Otherwise the search fails with $|U|<k$. Adjoin the $k$ vertices with the most neighbors in $U$ in the \emph{original} graph and prune to size $k$. Those vertices send at least as many directed incidences into $U$ as the optimal vertices, and each optimum edge touching $U$ contributes at least one incidence. Hence before pruning the union contains at least half as many edges as the number of optimum edges touching $U$. After pruning it still contains a constant fraction of that number. Unless it gives $\Omega(\rho k)$ edges, the optimum has $O(\rho k)$ edges touching $U$, and at most $kB(\rho)$ others by the failure guarantee.

Try every integer $\rho$ and return the best candidate, also considering the endpoints of any $\min\{|E(G)|,\lfloor k/2\rfloor\}$ edges, padded to size $k$. This last candidate gives $\Omega(\min\{\OPT,k\})$ edges. If $B(\rho)=O(\rho R)$, write $b\ge1$ for an absolute constant such that certification gives $\OPT\le b\rho kR$. For $\OPT\ge 2bkR$ the trial $\rho=\lfloor\OPT/(2bkR)\rfloor$ must give $\Omega(\OPT/R)$ edges. For smaller $\OPT$, the endpoint candidate suffices.
\end{proof}

\subsection{A local test and degree trimming}

Write $A$ for the adjacency matrix of the graph being tested, $\Ne(v)$ for a neighborhood, and $\Ne(I)$ for the union of neighborhoods of vertices in $I$. Write $s(x)=\sum_i x_i$ for the mass of a nonnegative vector. We repeatedly use the following local test, in the spirit of \citet{bccfv}. For any computed vector $x\in[0,1]^n$ and each $1\le b\le k$, take the $b$ largest entries of $Ax$ on a set $Y$, then the $b$ largest entries of $A\one_Y$ on a set $Z$. Break ties by vertex index. If $\one_Z^\top A\one_Y\ge\rho b$, the union is a local success, as edges are counted at most twice. Otherwise
\begin{equation}\label{eq:test}
 \sum_{i\in U}(Ax)_i\le \rho\max(s(x),|U|)\qquad (|U|\le k).
\end{equation}
Indeed, for $b=|U|>0$ and $x\ne0$, scaling $x$ by $\min(1,b/s(x))$ gives a vector of mass at most $b$ in the unit box. Its scalar product with $A\one_Y$ is bounded by that of $\one_Z$, and choosing $Y$ maximizes the sum on the left. The entries of $Ax$ greater than $\rho$ within any such $U$ consequently sum to at most $\rho s(x)$, by applying \Cref{eq:test} to their indices. If $s(x)\le k$, this holds over all vertices, since fewer than $k$ entries can exceed $\rho$.

The integer $C$ controls how many vertices we can afford to guess at once. Put $N=n/C$ and $\Lambda=\lceil\log_2 N\rceil$ for $1\le C\le n/2$. We will use $C\le L$ in \Cref{sec:short} and $C\ge\Lambda$ in \Cref{sec:long}. The distinction between $L$ and $\Lambda$ matters when $C$ is large.

\begin{lemma}\label{lem:trim}
A deterministic polynomial-time test either gives a local success or allows us to temporarily isolate a set of vertices at a cost of at most $2\rho k\lfloor N^{1/16}\rfloor$ induced edges in any $k$-set. After isolation the maximum degree $\Delta$ satisfies $\Delta\le\rho n/k$. If $k\ge N^{1/5}$, then for absolute constants $c,C_0,A_0>0$,
\begin{equation}\label{eq:degree}
 \Delta\le C_0\rho(n/k)\exp(-c\Lambda/\rho)
 \le A_0\rho^2 n/(k\Lambda).
\end{equation}
\end{lemma}
\begin{proof}
Let $b=\lfloor N^{1/16}\rfloor$ and let $S$ be the first $\min(n,2kb)$ vertices in decreasing degree order. Test the indicators of at most $2b$ consecutive blocks of $k$ vertices in $S$, padding the last block if necessary. On failure, each block sends at most $\rho k$ directed incidences into any $k$-set by \Cref{eq:test}. This proves the claim on the cost of isolating $S$. If $S$ covers the whole graph the degree bound is immediate. Otherwise, averaging the first block's incidences to a uniform $k$-set bounds its total degree by $\rho n$. Thus the largest degree $\Delta_0$ outside $S$, measured before isolation, is at most $\rho n/k$.

Before isolation also compute the expected number of vertices in $S$ with at least $\rho$ neighbors in a uniform $k$-set. If the expectation is at least $k$, fix a sample by conditional expectations and adjoin $k$ such vertices. The union has at least $\rho k/2$ edges, a local success. Conditional probabilities are hypergeometric tails, computable exactly in polynomial time.

Suppose $k\ge N^{1/5}$ and $N$ is sufficiently large. Fix a sufficiently small absolute $c>0$. For $\rho\ge c\Lambda$ the crude bound suffices. Otherwise suppose $\Delta_0>2\rho(n/k)e^{-c\Lambda/\rho}$ and mark $z=\lfloor2\rho(n/k)e^{-c\Lambda/\rho}\rfloor$ neighbors of each vertex in $S$. We have $z\ge2\rho$ for large $N$, since $n/k>2b$. Also $k\ge2\rho$ and $\rho e^{-c\Lambda/\rho}\le kz/n\le\rho$. Writing $(r)_s$ for a falling factorial, the probability of exactly $\rho$ marked neighbors for a fixed vertex is
\[
 \binom{k}{\rho}\frac{(z)_\rho(n-z)_{k-\rho}}{(n)_k}
 \ge\left(\frac{kz}{2\rho n}\right)^\rho
 \left(1-\frac{z}{n-k}\right)^k
 \ge e^{-c\Lambda-(4+\log 2)\rho}.
\]
The last estimate uses $k=o(n)$, $z/n\le\rho/k=o(1)$ and $\log(1-x)\ge-2x$ for $0\le x\le1/2$. For small enough $c$ the probability is at least $N^{-1/32}$, contradicting failure of the expectation test. This proves the first bound of \Cref{eq:degree}, absorbing bounded $N$ in the constant. The second follows since $z e^{-cz}$ is bounded for $z\ge0$.
\end{proof}

Henceforth $A$ is the adjacency matrix after temporary isolation. The algorithm tests the vectors specified below and terminates the search upon a local success. We can skip a zero vector whenever a test calls for normalization. We analyze failure by supposing that a set $H$ of size $h\le k$ has minimum internal degree at least an integer $d$. The algorithm tries every needed $h$. The set $H$, the bound $d$, and sets $P_v$ of exactly $d$ neighbors in $H$ fixed for every $v\in H$ are used only for analysis. A bound on minimum degree suffices since one can peel a set one vertex at a time, charging each edge when its first endpoint is removed.

\subsection{Walking between two unions of neighborhoods}\label{sec:walk}

The following search is useful when $C\Delta$ is comparable to $h$ or larger. It takes as an additional parameter an integer $1\le l\le L$ for the depth of its binary trees. It will suffice to take $l=L$ or $l=\Lambda$.

\begin{lemma}\label{lem:union}
Suppose $h>C$, $d\ge1$, and put
\[
 M=\max(1,C\Delta/h),\qquad p=\frac{d}{32}\min(1,Cd/h),\qquad \gamma=\frac{p}{4\rho\sqrt M}.
\]
Suppose $\gamma\ge4$ and $\gamma^l>\sqrt{h/C}$. There is a search using pairs of $C$-subsets and starting sets of size at most $C$, with the following consequences if it fails.
\begin{enumerate}
\item Some $1\le j\le l$ satisfies $M^j>h/C$ and $\gamma^{2j}\le\rho/128$.
\item If $Cd\le h$, in a bipartite graph constructed by the search there is an induced subgraph $F$ on copies of vertices in $H$ with minimum degree at least $p$. Each side has at least $C$ vertices. No set of at most $C$ vertices on one side of $F$ covers at least $Cp/2$ vertices of $F$ on the other side by its neighborhoods.
\end{enumerate}
The search takes $2^{O(C\Lambda+l)}n^{O(1)}$ time and polynomial space.
\end{lemma}
\begin{proof}
For every $C$-set $I$, form $U_I=\Ne(I)$ and $Z_I=\{v:\deg_{U_I}(v)>\rho M\}$. Test the indicators of both sets. Since $|U_I|\le Mh$, \Cref{eq:test} gives $|Z_I|<h$, and at most $\rho h$ incidences run from $Z_I$ to $H$. For each ordered pair $I,J$ use the bipartite graph between copies of $U_I\setminus Z_J$ and $U_J\setminus Z_I$ with edges inherited from $A$. It has maximum degree at most $\rho M$.

Choose $I,J$ independently and uniformly among $C$-subsets of $H$. Keep $v\in H$ on the first side only if $I$ meets $P_v$ and on the second side only if $J$ meets $P_v$. Each event has the same probability $q\ge1-e^{-Cd/h}\ge\tfrac12\min(1,Cd/h)$. Before removing $Z_J,Z_I$ the expected oriented edge count is at least $q^2hd$. Conditional on $I$, removing $Z_I$ on side two loses at most $q\rho h$ edges in expectation, by the incidence bound above. The other loss has the same bound. Since $qd\ge16p\ge4\rho$, at least $q^2hd/2$ edges remain in expectation, and the expected vertex count is at most $2qh$. Thus some nonempty outcome has at least $qd/4$ edges per vertex. Peeling vertices of degree below $p$ gives the desired $F$. The equal inclusion probabilities use only the designated neighbors and require no regularity of $H$.

On either side start a binary tree from every nonempty set of at most $C$ vertices, using both its indicator and the indicator of its bipartite neighborhood as separate starting vectors. Test each vector $x$ in $A$ by extending it by zero. In particular, each side of $F$ has at least $C$ vertices. Otherwise the smaller side's indicator tested against the larger side violates \Cref{eq:test} since $p>\rho$. Stop after $l$ transitions or if $s=s(x)>h$ or $s=0$. Otherwise let $z$ be the weights sent by $x$ along bipartite edges to the other side. The children are
\[
 x'_i=\frac{z_i\one[z_i\le2\rho]}{2\rho},
 \qquad x''_i=\frac{z_i\one[z_i>2\rho]}{\rho M}.
\]
Both are in the unit box. Their masses are bounded by $Ms/2$ and $s/M$, respectively, by the degree bound and \Cref{eq:test} since $z\le Ax$.

Write $f$ for the mass on the current side of $F$ divided by $\sqrt{s}$. At least $pf\sqrt s$ mass moves to the other side of $F$ and some child receives at least half before scaling. The two mass bounds imply its new ratio is at least $\gamma f$. Follow these choices starting from $C$ vertices of $F$, with $f=\sqrt C$. We must cross $h$ within $l$ steps since $f\le\sqrt s$. At a crossing from $s\le h$ to $s'>h$, testing against $H$ before and after the transition gives
\[
 \frac{d\gamma f}{\rho}\le\sqrt{s'}\le\sqrt{Ms}\le\frac{\sqrt M\,\rho h}{df}.
\]
Using $\gamma\le Cd^2/(128h\rho\sqrt M)$ gives $\gamma^2 f^2\le C\rho/128$. Thus a crossing at transition $j$ requires $\gamma^{2j}\le\rho/128$, and $M^jC>h$ by the mass bounds.

Now suppose $Cd\le h$. If at most $C$ vertices cover at least $Cp/2$ vertices of $F$, start with the indicator of their bipartite neighborhood. It has mass at most $C\rho M$ and gives $f\ge2\gamma\sqrt{C\rho}$. If its mass is at most $h$, the same growth argument forces a crossing and contradicts the crossing inequality. Otherwise testing against $H$ gives $dCp/2\le C\rho^2M$. For $M=C\Delta/h$ this gives $d^3\le64\rho^2\Delta$, implying $Cd^4/(\rho^2 h\Delta)\le64Cd/h\le64$, whereas $\gamma^2=Cd^4/(128^2\rho^2 h\Delta)$. For $M=1$, the inequality $dCp/2\le C\rho^2$ directly contradicts $d\ge p\ge16\rho$.

The number of sets of size at most $C$ is $2^{O(C\Lambda)}$ by the binomial bound. Each tree has $O(2^l)$ nodes. Depth-first enumeration suffices, and along a branch each update increases the bit length of a common denominator by $O(\log n)$.
\end{proof}

\section{Approaching the fourth root in polynomial time}\label{sec:short}

We prove \Cref{thm:short}. Fix $1\le C,u\le L$. In this section put $R=(n/(CL))^{1/4}n^{1/u}$. The essential step will combine two walks starting from the same vector. We first locate the parameter regime where this operation is necessary.

\subsection{When a union of neighborhoods is smaller than the target}

Suppose the graph after trimming contains a set $H$ of size $h\le k$ with minimum internal degree $d\ge K\rho R$, for a sufficiently large absolute constant $K$. Then $h\ge d\ge \rho n^{1/5}$ for large $n$. Define
\[
 m=\frac{h}{C\Delta},\qquad g=\frac{d^2\sqrt C}{\rho\sqrt{h\Delta}}.
\]
Since $\Lambda\ge L/2$ for sufficiently large $n$, by~\Cref{eq:degree} and $h\le k$, choosing $K$ large enough gives
\begin{equation}\label{eq:g}
 g\ge \frac{K^2}{\sqrt{C_0}}\sqrt{\rho/L}\,e^{cL/(4\rho)}n^{2/u}
 \ge 4096\max(1,\sqrt{\rho/L})n^{2/u}.
\end{equation}

Indeed $e^{cz/2}/z$ has a positive minimum on $z>0$. The extra factor $n^{2/u}$ will allow us to take only $O(\log(2u))$ stages.

\paragraph{Intersections of neighborhoods.}
Let $\ell=\lceil\log_2(2u)\rceil$ and $b=100\ell$. Test indicators of all intersections of up to $b$ neighborhoods, including the initial set of all vertices. Suppose two nonempty sets $S,T$ of size at most $k$ satisfy the following conditions. Each vertex of $T$ has at least $D$ neighbors in $S$, and
\begin{equation}\label{eq:dense}
 D>2\rho n^{2/b},\qquad |T|(D/(2|S|))^b\ge1 .
\end{equation}
Start with $W=V$. While $|W|\ge |S|$, shrink $W$ as follows. At most $\rho n^{2/b}$ vertices of $S$ have more than $|W|n^{-2/b}$ neighbors in $W$ by~\Cref{eq:test}. Each vertex of $W\cap T$ still has at least $D/2$ neighbors among the remaining vertices of $S$. Intersect $W$ with the neighborhood of one of these that preserves at least a $D/(2|S|)$ fraction of $W\cap T$. After at most $b$ steps $|W|<|S|$, with at least $|T|(D/(2|S|))^b$ vertices of $T$ left. Testing against $S$ contradicts failure whenever
\begin{equation}\label{eq:dense2}
 D\,|T|(D/(2|S|))^b>\rho |S|.
\end{equation}
For $S=T=H$ and $D=d$ these conditions hold if $Cd>h$, since $d/\rho\ge n^{1/5}$ and $(2C)^b=n^{o(1)}$.

\paragraph{Two unions of neighborhoods.}
Suppose $Cd\le h\le C\Delta$. Use \Cref{lem:union} with depth $L$. Then $M=C\Delta/h$, $p=Cd^2/(32h)$ and $\gamma=g/128\ge32$. A crossing at transition $j$ requires $\gamma^{2j}\le\rho/128$. By \Cref{eq:g} this is impossible for $\rho>L^2$ at $j\ge2$, and for $u<\sqrt L$ with $\rho\le L^2$ at any $j$ for large $n$.

If $M^{\ell}\le h/C$, the first $\ell$ transitions cannot cross. For $u\ge\sqrt L$ we have $\gamma^{2\ell}\ge L^5$, so a later crossing is impossible when $\rho\le L^2$ as well. We may assume $M^\ell>h/C$. In this case $\sqrt M\ge n^{1/(11\ell)}$ for large $n$, using $h/\rho\ge n^{1/5}$ and $C\le L$.

In the subgraph $F$ guaranteed by \Cref{lem:union}, greedily select up to $C$ vertices on the first side of $F$, each contributing at least $p/2$ previously uncovered neighbors in $F$, stopping also when $Cp/2$ neighbors are covered. If the set $S$ of covered neighbors has size less than $Cp/2$ at termination, every first-side vertex has at least $p/2$ neighbors in $S$, including those selected. Take $T$ to be the first side, of size at least $p$, and $D=p/2$. Here $D/(2|S|)\ge1/(2C)$ and $p/\rho\ge\sqrt M\ge n^{1/(11\ell)}$. Since $b=100\ell$ and $\ell^2\log(2C)=o(\log n)$, we have $p/(\rho C(2C)^b)\to\infty$ and $p/(\rho n^{2/b})\to\infty$. This proves~\Cref{eq:dense} and~\Cref{eq:dense2}. Consequently the greedy selection covers at least $Cp/2$ vertices, contradicting the second part of \Cref{lem:union}.

Thus failure implies $Cd\le h$ and $h>C\Delta$. In particular $\Delta<h$.

\subsection{Expansion and restriction}

For an ordered tuple of $a\le C$ vertices, write $D_a$ for restriction to the union of their neighborhoods, suppressing the tuple in the notation. We enumerate all tuples. In the analysis their entries are independent uniform vertices in $H$. A vertex $i\in H$ is retained whenever the tuple meets $P_i$, an event of probability $q_a=1-(1-d/h)^a\ge ad/(2h)$ since $Cd\le h$. Testing each union of $C$ neighborhoods against $H$ gives $q_C hd\le \rho h$ by averaging, since $C\Delta<h$. Thus
\begin{equation}\label{eq:range}
  g/\sqrt m=Cd^2/(\rho h)\le 2,\qquad m\ge g^2/4.
\end{equation}

Test all computed vectors in the unit box used below. For $c(i,j)=(A^2)_{ij}$, testing the neighborhood of $i$ gives
\begin{equation}\label{eq:codeg}
 \sum_{j:c(i,j)>\rho}c(i,j)\le\rho\Delta,
\end{equation}
since $\Delta<h$. Define $E(x)_i=(Ax)_i\one[(Ax)_i\le\rho]/\rho$ and $t(x)=\sum_{i\in H} x_i$. By~\Cref{eq:test},
\begin{equation}\label{eq:ops}
 s(E(x))\le\Delta s(x)/\rho,\qquad t(E(x))\ge dt(x)/\rho-s(x).
\end{equation}
For any computed nonnegative $y$ independent of the next tuple, test $y/\|y\|_\infty$ if nonzero. Conditional on $y$, a union bound and~\Cref{eq:test} give
\begin{equation}\label{eq:restrict}
 \E s(D_a y)\le (a\rho/h)\max(s(y),h\|y\|_\infty),\qquad \E t(D_a y)\ge q_a t(y).
\end{equation}

Maintain a prescribed mass bound $C\rho\le B\le h$. To enforce a new bound $B'$ on an output $y$, divide by $\max(1,s(y)/B')$. If $\E s(y)\le bB'$, some scaled output has hidden mass at least $\E t(y)/(1+b)$. Indeed the unscaled hidden mass is bounded by the largest scaled hidden mass times $1+s(y)/B'$.

For $s(x)\le B$ put $f=t(x)/\sqrt{\rho B}$ and $F=d\sqrt{C}/\sqrt{\rho\Delta}=\sqrt{Cg}\,m^{1/4}$. Use the ratio $\phi=f/F$. The unknown values $t(x)$, $F$, and $\phi$ are never computed. Starting with indicators of unions of $C$ neighborhoods at $B=C\Delta$, some tuple gives $t(x)\ge h q_C\ge Cd/2$, so $\phi\ge 1/2$. Whenever $\phi\ge 1/2$, we have $dt(x)/(\rho B)\ge g/2$.

For $1\le a\le C$ put $M=h/(a\Delta)=mC/a$. Suppose $\phi\ge1/2$. When $B'=B/M\ge C\rho$, take $D_a E(x)$ and scale to $B'$. By~\Cref{eq:ops,eq:restrict}, the expected mass is at most $B/M$ since $\Delta B/\rho\ge h$ in this range. The expected hidden mass is at least $ad^2t(x)/(4h\rho)$. Some scaled output satisfies
\begin{equation}\label{eq:linear}
 \phi'\ge (g/8)\sqrt{a/C}\,\phi .
\end{equation}
Assuming $\phi\ge 1/2$, the search can stop as soon as $C\rho\le B<C\rho m$. Indeed, $s(E(x))\le\Delta B/\rho<h$. Also $t(x)\le B$ implies $t(x)\ge \rho f^2\ge \rho F^2/4$. Therefore testing $E(x)$ gives, on failure,
\begin{equation}\label{eq:end}
 \rho h\ge d\,t(E(x))\ge\frac{d^2t(x)}{2\rho}
 \ge\frac{d^2F^2}{8}=\frac{g^2\rho h}{8},
\end{equation}
which is impossible. This final expansion uses no guesses.

\subsection{Combining continuations}\label{sec:combine}
A continuation of $x$ consists of three ordinary steps with tuples of size $a$, without intermediate rescaling. All tuples are independent in the analysis.
\begin{lemma}\label{lem:combine}
Suppose $s(x)\le B\le h$, $\phi\ge 1/2$ and $B'=B^2/(hM^7)\ge C\rho$. With seven tuples of size $a$, the search either returns a local success or produces a vector of mass at most $B'$ satisfying $\phi'\ge 2^{-14}g^8(a/C)^{7/2}\phi^2$.
\end{lemma}
\begin{proof}
Form two continuations of $x$, denoted by $y_0=x,\ldots,y_3=y$ and $\widetilde y_0=x,\ldots,\widetilde y_3=\widetilde y$. We have $B\ge C\rho M^7$ since $B\le h$.

\paragraph{Testing the excluded set.}
Compute $w=A^2 y/\rho$. Then $s(w)\le\Delta^2s(y)/\rho$ and $\|w\|_\infty\le\max(\Delta,s(y))$ by testing $y$ against each neighborhood. Let $D=s(y)+\rho h/\Delta$. We have $M^7\le h/\rho$ and $a\le L$. Consequently $\Delta^2/(\rho h)=h/(\rho a^2 M^2)\ge(h/\rho)^{5/7}/L^2\ge1$ for large $n$. Testing the normalized $w$ gives
\[
 \max_{|Q|=h}\sum_{i\in Q}(Aw)_i
 \le\max(\Delta^2s(y),\rho h\max(\Delta,s(y)))\le\Delta^2 D.
\]
Thus $U=\{i:(Aw)_i>2\Delta^2 D/h\}$ has size at most $h/2$. Testing $\one_U$ gives
\begin{equation}\label{eq:bad}
 d|U\cap H|\le\sum_{i\in H}(A\one_U)_i\le\rho h .
\end{equation}

\paragraph{Applying the filter.}
Let $v_2$ be $\widetilde y_2$ with $U$ zeroed out. Keep the unfiltered discard decisions, setting
\[
 r_i=\rho^{-1}(Av_2)_i\one[(A\widetilde y_2)_i\le\rho],\qquad v_3=D_a r
\]
with the second continuation's third tuple. Then $v_3\le\widetilde y$. Compute the vector
\[
 Z_z=\rho^{-2}(Ay)_z(Av_3)_z\,\one[(Ay)_z\le\rho,\ (A\widetilde y)_z\le\rho].
\]
It lies in the unit box. Apply the seventh restriction to $Z$ and scale to $B'$.

\paragraph{Total mass.}
By~\Cref{eq:ops,eq:restrict}, $\E s(y_{j+1})\le\E s(y_j)/M+a\rho$. Thus $\E s(y_j)\le B/M^j+2a\rho\le2B/M^j$ for $j\le3$. The same holds for the second continuation. Also $\E D\le 3B/M^3$ since $\rho h/\Delta=\rho aM$.

Condition on the first continuation and the first two tuples of the second. Test the normalized coordinatewise product of $w$ and $r$. Since the sixth tuple is independent of this product,~\Cref{eq:restrict} gives
\[
 \E[\langle w,v_3\rangle\mid\text{history}]
 \le a\rho\max(\Delta,s(y))+\frac{a}{h}\langle Aw,v_2\rangle
 \le a\rho(\Delta+s(y))+\frac{2D}{aM^2}s(\widetilde y_2).
\]
The last inequality holds since $v_2$ vanishes on $U$. By independence,
\[
 \E\langle w,v_3\rangle
 \le a\rho\Delta+2a\rho B/M^3+12B^2/(aM^7)\le 15B^2/(aM^7).
\]
Indeed $B^2\ge a\rho hM^7$, and $B/(\rho M^4)\ge\sqrt{h/(\rho M)}\ge(h/\rho)^{3/7}\ge a^2$. Since $s(Z)\le\langle w,v_3\rangle/\rho$, the last restriction gives $\E s(D_a Z)\le15B'+a\rho\le16B'$.

\paragraph{Tracking paths.}
For one unfiltered continuation, start with weights $x_i$ on $H$. Send weight only from $i$ to $P_i$, keeping the division by $\rho$ and all expansion discard decisions. At a restriction retain a contribution at $i$ only if the tuple meets $P_i$. These weights are dominated pointwise by the computed vectors. Include the last expansion leading to the meeting.

Divide the tracked weights after $j$ pairs by $T_j=t(x)(q_a d/\rho)^j$ and after the final expansion by $T_*=(d/\rho)T_3$. Without discards, the expected normalized weight on each path is its probability under the walk starting with distribution $x_i/t(x)$ on $H$ and stepping uniformly from $i$ to $P_i$. Each step sends a factor $1/\rho$ along each of $d$ edges, and a restriction retains a fixed path with probability $q_a$. This identity gives an upper bound on every path event when we discard contributions.

At expansion after $j$ pairs, including $j=3$, the expected normalized loss from threshold discards is at most
\[
 \frac{\rho\,\E s(y_j)}{dT_j}\le\frac4g\left(\frac{\rho}{q_a d M}\right)^j .
\]
Indeed,~\Cref{eq:test} bounds the discarded weight after division by $\rho$ by $s(y_j)$. Subsequent normalized steps cannot increase its expected total. Since $q_a d M/\rho\ge d^2/(2\rho\Delta)=g\sqrt m/2$, summing costs at most $8/g$.

In the analysis discard paths $(i_0,\ldots,i_4)$ with $c(i_j,i_{j+2})>\rho$ for $j=0$ or $2$. Conditional on a segment's starting vertex, each two-edge path has probability $1/d^2$. By~\Cref{eq:codeg} the loss is at most $2\rho\Delta/d^2=2/(g\sqrt m)$. Each retained two-step segment reaches any specified vertex by at most $\rho$ paths. Thus the expected normalized weight passing through $i$ at time two and ending at $z$ is at most $(\rho/d^2)^2$ for every $i,z$.

\paragraph{Loss at the meeting.}
Let $\pi_z$ be the expected remaining normalized weight at $z$. We have $\sum_{z\in H}\pi_z\ge0.9$. The unfiltered continuations are independent conditional on the fixed $x$. Before the filter the expected sum of products on $H$, divided by $T_*^2$, is therefore $\sum_z\pi_z^2\ge0.81/h$. Conditional on the first continuation, the filter removes from the second at most
\[
 |U\cap H|(\rho/d^2)^2\le\frac{\rho^3 h}{d^5}
 =\frac1h\,\frac{\sqrt{\rho/h}\,C^{5/2}m^{5/4}}{g^{5/2}}\le\frac1{100h}
\]
expected normalized weight at any fixed $z$, by~\Cref{eq:bad}. For the last inequality, $m^7\le h/\rho$ and $C\le L$ give an upper bound of $L^{5/2}(\rho/h)^{9/28}$ on the multiplier of $1/h$, which tends uniformly to zero. This uses the unfiltered discard decisions even after removing $U$. Multiplying by the first continuation's normalized weights and averaging costs at most $1/(100h)$ since their expected sum is at most one.

Thus $\E t(Z)\ge T_*^2/(2h)$. The last restriction and scaling give some output with hidden mass at least $q_a T_*^2/(34h)$. Substituting $q_a\ge ad/(2h)$ gives
\[
 \phi'\ge \frac{a^7d^{15}M^{7/2}F}{34\cdot 2^7(\rho h)^{15/2}}\phi^2
 =\frac{g^8(a/C)^{7/2}}{34\cdot 2^7}\phi^2,
\]
which proves the lemma.
\end{proof}

\subsection{Scheduling the guesses}\label{sec:schedule}
Start with unions of $C$ neighborhoods at $B=C\Delta$. We need only reach $B\in[C\rho,C\rho m)$ with $\phi\ge1/2$, since~\Cref{eq:end} then forces success. Write $J=\log_m(h/(C\rho))$ and $B=h/m^j$. We start at $j_0=1$. At stage $i\ge0$ let $a_i=\lceil C/2^i\rceil$ and $\lambda_i=\log_m(h/(a_i\Delta))$. Then $1=\lambda_0\le\lambda_i\le1+i$. An ordinary step with tuple size $a_i$ adds $\lambda_i$ to $j$. \Cref{lem:combine} replaces $j$ by $2j+7\lambda_i$.

First schedule only combinations, one at each stage $0,\ldots,r-1$, for the largest $r$ such that $j_r\le J$, where $j_{i+1}=2j_i+7\lambda_i$. The gap $J-j_r$ is less than $j_r+7\lambda_r$ and hence at most $40\cdot2^r$, since $\sum_{i\ge0}(1+i)/2^{i+1}=2$. For $i=0,\ldots,r$, greedily insert ordinary steps of tuple size $a_i$ with $r-i$ combinations remaining, charging each $2^{r-i}\lambda_i$ against the final gap. This uses at most $40$ such steps initially and at most one at each later stage, because the preceding remainder is less than $2^{r-i+1}\lambda_{i-1}$. The last remainder is $\delta<\lambda_r$. If $\delta\ge1$, use one final ordinary step with the smallest $a$ in $[a_r,C]$ whose increment is at most $\delta$. Its increment is greater than $\delta-1$ since adjacent increments differ by at most $\log_m2\le1$. We end in $(J-1,J]$. All intermediate bounds are legal since the index only increases.

To verify the guarantees, let $\phi_*\ge1/2$ be the starting lower bound. On failure of all tests some branch starts stage $i$ with $\phi\ge 2^{10i}\phi_*$. This holds initially. The stage's ordinary steps lose at most a factor $2^i$ altogether by~\Cref{eq:linear}, since $a_i/C\ge2^{-i}$, there are at most two steps for $i>0$, and stage zero loses nothing. If another combination remains, \Cref{lem:combine} yields
\[
 \phi'\ge 2^{-14}g^8\,2^{-7i/2}(2^{9i}\phi_*)^2\ge 2^{10(i+1)}\phi_* .
\]
Thus the invariant holds throughout, and at the end $\phi\ge\phi_*$. Enumeration never needs to identify the good branch.

By~\Cref{eq:g} and~\Cref{eq:range}, $J\le u$. Skip guesses with $m<2$, $C\Delta<C\rho$, $C\Delta\ge h$ or $h/m^{u+1}\ge C\rho$. All other guesses have $J<u+1$. Hence $r=O(\log(2u))$. The total number of guessed vertices is $O(C+\sum_{i=0}^r a_i)=O(C+\log(2u))$ in the search. All scheduling comparisons can use rational mass bounds without evaluating logarithms. In particular one can try each proposed insertion by simulating the rest of the combinations and comparing the final bound with $C\rho$.

For bit complexity, within a continuation the coordinates have a common denominator multiplied by at most $\rho$ per step. Filtering a vector only sets entries to zero. The auxiliary vector $w$ is used for comparisons and tests only. A product in the definition of $Z$ at most doubles the previous common denominator's bit length up to $O(\log n)$ additive bits. Scaling a vector of entries $z_i/D$ to a smaller mass bound $P/T$ gives entries $Pz_i/(T\sum_j z_j)$, so mass rescaling increases bit length by the bit length of the prescribed bound plus $O(\log n)$. The prescribed bounds have polynomial bit length since their recurrences involve $O(\log(2u))$ squarings and otherwise only multiplications and divisions by numbers of polynomial bit length. The vector computation likewise has $O(\log(2u))$ doublings. Thus the bit lengths are polynomial and depth-first enumeration takes polynomial space and time $n^{O(C+\log(2u))}$.

The intersections tested before these combinations take $n^{O(\log(2u))}$ time, and \Cref{lem:union} takes $n^{O(C)}$ time. If every test fails, peeling bounds the number of induced edges on each set of at most $k$ vertices in the trimmed graph by $K\rho kR$. Restoring the trimmed vertices costs $O(\rho k N^{1/16})=O(\rho kR)$ more edges by \Cref{lem:trim}. Bounded $n$ can be absorbed by increasing the absolute constant. Applying \Cref{lem:collect} completes the proof of \Cref{thm:short}.

\section{Crossing the fourth root with more time}\label{sec:long}

For $\lceil L\log_2 L\rceil\le t\le L^2$ and sufficiently large $n$, take $u=L$ and $C=\lceil t/L\rceil$ in \Cref{thm:short}. Then $n^{1/u}\le2$ and $n^{O(C+\log(2u))}=2^{O(t)}$. To prove \Cref{thm:long} for larger $t$, we use a different algorithm. Recall that $N=n/C$ and $\Lambda=\lceil\log_2 N\rceil$. We shall obtain factor $O(R)$ for $R=(N/\Lambda)^{1/4}$ in time $2^{O(C\Lambda)}n^{O(1)}$ when $\Lambda\le C\le n/2$.

\subsection{Locating the relevant parameters}

We may henceforth assume $N$ is sufficiently large. Indeed, we test all sets of size at most $4C$, which suffices when $k\le4C$. When $k>4C$ and $N$ is bounded, testing the indicator of the $k$ highest-degree vertices in the original graph of the search bounds their total degree on failure by $\rho n\le \rho Nk/4=O(\rho k)$. Thus the algorithm needs no numerical cutoff for $N$.

Suppose the graph after trimming contains a set $H$ of size $h\le k$ with minimum internal degree at least $d=\lceil K\rho R\rceil$, where $K$ is a sufficiently large absolute constant. We derive a contradiction if all searches fail. Guess $h$ and handle $h\le 4C$ by enumeration. Since $\Delta\ge d>\rho$, put $D=\Delta/\rho>1$ and $u=h/C>1$. Apply the local test in the graph after isolation to every vector used below, including intermediate vectors and all indicators of sets of size at most $4C$. Put $\ell=\Lambda$, so $\ell\le C$ and $2^\ell\ge N$.

\begin{lemma}\label{lem:coarse}
A preliminary $2^{O(C\Lambda)}n^{O(1)}$-time search ensures on failure that
\[
 d<16\rho R_0,\qquad R_0=\exp\left(\frac{\log D \log u}{\log D+\log u}\right).
\]
\end{lemma}
\begin{proof}
Keep one vector $x_J$ per $m$-set of vertices. Initially $m=C$, $x_J=\one_J$, and $B=C$. Perform $\ell+1$ updates, testing every vector before each update and at the end. The first update is an expansion, so at most $\ell$ updates increase $m$ and $m\le 2C$. Brackets $[\,\cdot\,]_1$ cap entries at one. The common scalar $B$ determines which update to use.
\begin{itemize}
\item If $B\le h$, replace each vector by $[Ax_J/(4\rho)]_1$ and multiply $B$ by $D$.
\item If $B>h$, set $M=m+1$ and for each $M$-set $J$ form
\[
 x'_J(i)=\left[\frac1{4\rho}\sum_{j\in J}A_{ij}x_{J\setminus\{j\}}(i)\right]_1.
\]
Replace $m$ by $M$ and divide $B$ by $u$.
\end{itemize}
For the analysis take $J$ uniformly among $m$-subsets of $H$. Let $S=\E\|x_J\|_1$ and $T=\E\sum_{i\in H}x_J(i)$. For a restriction step, writing $I$ for a uniform $m$-subset of $H$, we use the counting identity
\begin{equation}\label{eq:pool}
 \E_{|J|=M}\sum_{j\in J} f(J\setminus\{j\},j)
 =\frac{M}{h-m}\E_I\sum_{j\in H\setminus I} f(I,j).
\end{equation}
Both sides count the same pairs. Inductively $S\le B$. For expansion this follows from the degree bound. For restriction, \Cref{eq:pool} and \Cref{eq:test} give $S'\le M(B+h)/(4(h-m))\le B/u$, since $M\le2C$ and $h>4C$.

Expansion gives $T'\ge(dT-\rho B)/(4\rho)$ by the bound on entries above $\rho$. In restriction, the omitted $j\in I$ in~\Cref{eq:pool} cost at most $\rho h$ before the multiplier, by testing $\one_I$ against $H$. The unscaled sum at $i$ is bounded by $(A\one_J)_i$, so capping costs at most $\rho M$ in unscaled mass on $H$. Hence $T'\ge M(dT-2\rho h)/(4\rho h)$ whenever the latter is positive.

Let $\theta=\log u/\log(Du)$ and $F(B)=C(B/C)^\theta$. Then $D^\theta=u^{1-\theta}=R_0$. If $d\ge16\rho R_0$, we claim $T/F(B)$ grows by a factor of at least $2$ at each step, starting at one. When $B\le h$, $F(B)\ge B/R_0$, so $T'\ge dT/(8\rho)$ and $F(DB)=R_0 F(B)$. When $B>h$, $F(B)\ge h/R_0$, so $T'\ge dT/(8\rho u)$ and $F(B/u)=R_0F(B)/u$. This proves the claim. But $T\le\min(B,h)$ implies $T/F(B)\le R_0\le N^{1/4}$, a contradiction after $\ell+1$ updates.
\end{proof}

A second preliminary test ensures $Cd/h<64\log N$. For every multiset of $C$ vertices, test the indicator of the $h$ vertices having the most neighbors in it, counting multiplicities. To analyze the test, suppose $\mu=Cd/h\ge64\log N$ and draw $C$ times independently and uniformly from $H$. Each vertex of $H$ has expected count at least $\mu$. Each vertex with fewer than $d/4$ neighbors in $H$ has expected count below $\mu/4$. By the multiplicative Chernoff bounds, the probability that a given vertex of the former kind falls below $\mu/2$, or one of the latter kind reaches $\mu/2$, is at most $e^{-\mu/12}$ in either case. For the latter bound one may increase the binomial success probability to $d/(4h)$. The expected total number of these errors is at most $n e^{-\mu/12}<h/2$, since $n/h\le N$. Hence some multiset makes at least half of the top $h$ vertices have at least $d/4$ neighbors in $H$. Testing against $H$ in~\Cref{eq:test} gives $hd/8\le\rho h$, a contradiction.

Since $Du\le N$ and $R_0\ge KR/16$, the identity
\[
 4\log R_0=\log(Du)-\frac{(\log D-\log u)^2}{\log(Du)}
\]
implies $Du=\Omega(N/\Lambda)$ and $|\log D-\log u|=O(\sqrt{\log N\log\Lambda})$. In particular,
\begin{equation}\label{eq:parameters}
 D,\ u,\ k/C=N^{1/2}\exp\big(O(\sqrt{\log N\log\Lambda})\big),\qquad
 \rho\le\frac{64u\log N}{KR}\le N^{1/4+o(1)}.
\end{equation}
Here $u\le k/C\le N/D$ by the crude degree bound, and $\Lambda=\Theta(\log N)$. Consequently $N^{1/3}\le n/k\le N^{2/3}$ for large $N$. \Cref{lem:trim} yields
\begin{equation}\label{eq:product}
 \Delta u\le A_0\rho^2 N/\Lambda=A_0\rho^2 R^4.
\end{equation}

\subsection{Ruling out large unions of neighborhoods}

Suppose $h\le16C\Delta$. In \Cref{lem:union} set $l=\Lambda$ and $M=\max(1,\Delta/u)$. For $Cd\le h$ we have $M\le16\Delta/u$, so \Cref{eq:product} and $\Delta u\le\rho N$ imply
\[
 \gamma=\frac{d^2}{128\rho u\sqrt M}
 \ge\frac{d^2}{512\rho\sqrt{\Delta u}}
 \ge\frac{K^2}{512}\max\left\{A_0^{-1/2},\sqrt{\rho/\Lambda}\right\}.
\]
If $Cd>h$, then $M\le N^{1/4+o(1)}$ by \Cref{eq:parameters}, so $\gamma=d/(128\rho\sqrt M)\ge N^{1/8-o(1)}$. In both cases $\gamma\ge4$ for large enough $K,N$ and $\gamma^\Lambda>\sqrt{h/C}$.

The first part of \Cref{lem:union} requires a $j$ with $M^j>u$ and $\gamma^{2j}\le\rho/128$. Since $M\le N^{1/4+o(1)}<u$, we have $j\ge2$. For $Cd>h$, $\gamma^4\ge N^{1/2-o(1)}>\rho$ by \Cref{eq:parameters}. For $Cd\le h$ and $\rho\ge\Lambda^2$, the lower bound on $\gamma$ implies $\gamma^4>\rho$ for sufficiently large $K$. Finally, if $\rho<\Lambda^2$, then $\log M=O(\sqrt{\log N\log\Lambda})$. Even $\lceil2\log_2\Lambda\rceil$ steps cannot cross since $M^{\lceil2\log_2\Lambda\rceil}=N^{o(1)}<u$. After that many steps $\gamma^{2j}>\rho$. This rules out all cases.

\subsection{Reusing guesses without averaging}
Assume $h>16C\Delta$. Then $\Delta^2\le A_0\rho^2 R^4/16$ by~\Cref{eq:product}. In particular, taking $K$ large enough gives $d^2\ge64\rho\Delta$. Also $\rho\le u/(16D)=N^{o(1)}$ by~\Cref{eq:parameters}. We describe a deterministic search and then use a random walk to analyze it.

\paragraph{The search.}
Use two labeled copies of the vertices. The current side starts at 0 and changes only upon expansion. A guess is a vertex with a side label. For a pool $J$ of guesses write $J^-$ for the vertices in it labeled with the side opposite to the current one. Define a vector on the current side for every $m$-subset of the $2n$ labeled vertices. Initialize $m=C$, $x_J=\one_{\Ne(J^-)}$, $B_*=4C\rho$, $B=B_*D$, and $u_*=h/B_*>4D$. Test every vector and perform $\ell$ updates, testing after each.
\begin{itemize}
\item If $B\le h$, expand to $[Ax_J/(2\rho)]_1$, change sides, and set $B\gets DB$.
\item If $B>h$, increase the pool size to $M=m+1$ and define the vector of each new pool $J$ by
\begin{equation}\label{eq:max}
 x'_J(i)=\max_{j\in J^-} A_{ij}\,x_{J\setminus\{j^-\}}(i).
\end{equation}
Here $j^-$ denotes the labeled copy being removed and an empty maximum is zero. Keep the current side and divide $B$ by $u_*$.
\end{itemize}
Since $B$ starts below $h$ and never exceeds $Dh$, two restrictions cannot be consecutive. The maximum in~\Cref{eq:max} avoids the divisor proportional to $\rho$ used in \Cref{lem:coarse}.

Let $\mathcal H$ denote both labeled copies of $H$. At each layer write $S=\E_J\|x_J\|_1$ and $T=\E_J\sum_{i\in H}x_J(i)$, with $J$ uniform among $m$-subsets of $\mathcal H$. Then $S\le B$ initially and after expansion by the degree bound. For restriction, bound the maximum by a sum and apply~\Cref{eq:pool} with $2h$ in place of $h$. Only the opposite side contributes, so~\Cref{eq:test} gives
\[
 S'\le\frac{M}{2h-m}\rho(B+h)\le\frac{4C\rho B}{h}=B/u_*.
\]

\paragraph{A walk with few repeated choices.}
For each $v\in H$ choose $P_v$ of size $d$ as before. We generate a walk on $H$ starting uniformly there, using one edge at every expansion. Write $q(v,w)$ for the number of common neighbors of $v,w$ in the ambient graph $A$. Test the indicator of every neighborhood. Since $\Delta<h$, on failure
\begin{equation}\label{eq:pairprob}
 \sum_{w:q(v,w)>\rho}q(v,w)\le\rho\Delta.
\end{equation}
Call a directed choice $v\to z$ with $z\in P_v$ admissible if at most $d/4$ members $w$ of $P_z$ have $q(v,w)>\rho$. At most $4\rho\Delta/d\le d/4$ choices at $v$ are inadmissible, by counting the two-step paths in~\Cref{eq:pairprob}. At $z$, choose uniformly from the admissible choices out of $z$, further requiring $q(v,w)\le\rho$ if the preceding vertex was $v$. There are at least $d/2$ choices. At the initial vertex choose uniformly from all admissible choices. Every transition probability is at most $2/d$, conditional on the history. At any time at least two transitions later the conditional probability of any given endpoint is at most $4\rho/d^2$. Indeed, condition up to the last two steps. At most $\rho$ intermediate vertices can lead to the specified endpoint, and each path has probability at most $4/d^2$.

At initialization and at each restriction, independently given the walk, draw one guess uniformly from $P_v$ at the current vertex $v$, labeled with the opposite side. At initialization also choose $C-1$ auxiliary guesses uniformly without replacement from $\mathcal H$ excluding the initial guess. The pool grows by adjoining the new guess at each restriction. Call a collision the presence, at the time of a draw, of an earlier or auxiliary guess in the oppositely labeled copy of $P_v$. At initialization check the auxiliary guesses against $P_v$ as well. We discard paths at their first collision.

The probability of any such collision is $o(1)$. For auxiliary guesses the union bound is at most $(\Lambda+1)Cd/(2h-1)=o(1)$, since $Cd/h=d/u\le N^{-1/4+o(1)}$ by~\Cref{eq:parameters} and $\rho\le N^{o(1)}$ in this case, using $d=\lceil K\rho R\rceil$. For two distinct draws, at least one expansion intervenes. At odd distance the labels preclude a collision. At even distance at least two, condition on the walk through the earlier vertex $v$. For the distribution $p$ of the later vertex we have $\|p\|_\infty\le4\rho/d^2$. The probability of a collision with that earlier guess is at most
\[
 \frac1d\sum_{w\in H}p_w q(v,w)
 \le \frac{\rho}{d}+\frac{4\rho^2\Delta}{d^3}\le \frac{2\rho}{d},
\]
by~\Cref{eq:pairprob} and $d^2\ge64\rho\Delta$. Summing over $O(\Lambda^2)$ pairs proves the claim.

\paragraph{Comparing the walk with the stored vectors.}
Define a positive scale $W$, initially $Cd/2$. Multiply $W$ by $d/(4\rho)$ on expansion and by $d(m+1)/(2h-m)$ on restriction, using the old value of $m$. We show that after a further loss of at most $1/4$ of the original probability, made only at expansions, the surviving probability at every state $(J,i)$ is at most
\begin{equation}\label{eq:dom}
 \frac{x_J(i)}{W\binom{2h}{m}}.
\end{equation}
All states in this assertion use guesses in $\mathcal H$ and $i\in H$. We work with unnormalized probabilities and never redistribute discarded probability.

Initially a surviving pair $(J,i)$ determines the unique guess in the opposite copy of $P_i$. Its probability is at most $1/(hd\binom{2h-1}{C-1})$, which equals the right-hand side of~\Cref{eq:dom} when the pair is possible. At restriction, a surviving new state again determines the unique new guess in that copy of $P_i$. Its previous pool is therefore fixed. The choice has probability $1/d$, so \Cref{eq:max} and the ratio of the two binomial coefficients give~\Cref{eq:dom} at the new scale. The use of the maximum is justified by this uniqueness even when several ambient neighbors belong to the pool.

At expansion, the bound $2/d$ on transitions gives~\Cref{eq:dom} for the uncapped vector $Ax_J/(2\rho)$ and the new scale $W'$. Discard just enough probability at each state to respect the cap, proportionally across histories ending there. The discarded probability is at most
\begin{equation}\label{eq:loss}
 \frac1{W'}\E_J\sum_{i\in H}\left(\frac{(Ax_J)_i}{2\rho}-1\right)^+
 \le \frac{B}{2W'},
\end{equation}
by~\Cref{eq:test}. The collision estimate for the original process still bounds all collision losses after these discards.

Put $\theta_*=\log u_*/\log(Du_*)$, $F_*(B)=B_*(B/B_*)^{\theta_*}$, and $R_*=D^{\theta_*}=u_*^{1-\theta_*}$. By~\Cref{eq:product},
\[
 R_*\le (Du_*)^{1/4}=\left(\frac{\Delta u}{4\rho^2}\right)^{1/4}\le (A_0/4)^{1/4}R.
\]
Thus $\gamma=d/(8\rho R_*)\ge4$ for sufficiently large $K$. Initially $W/F_*(B)=\gamma$. At expansion $F_*$ increases by a factor $R_*$. At restriction $F_*$ changes by a factor $R_*/u_*$, while the ratio of the new $W$ to the old one is at least $dC/(2h)$. In both cases $W/F_*(B)$ grows by a factor at least $\gamma$. Before an expansion after $j$ updates, $B\le h$, so $F_*(B)\ge B/R_*$. Thus $W'\ge\gamma^{j+1}F_*(B)d/(4\rho)\ge 2\gamma^{j+2}B$. Consequently~\Cref{eq:loss} is at most $1/(4\gamma^{j+2})$. Summing gives less than $1/4$.

After $\ell$ updates more than half of the probability remains. Summing~\Cref{eq:dom} gives $W/2\le T\le\min(B,h)$. But $\min(B,h)/F_*(B)\le R_*$ and $W/F_*(B)\ge\gamma^{\ell+1}>2N^{1/4}\ge 2R_*$, since $Du_*\le N$. This contradiction completes the search analysis.

\subsection{Running time and choice of parameters}

If all tests fail, peeling in the trimmed graph and restoring the isolated vertices as in \Cref{sec:short} again give $B(\rho)=O(\rho R)$. By \Cref{lem:collect} this proves the desired approximation.

The algorithm uses only a constant number of nested enumerations of sets or multisets of size $O(C)$ before the vector computations. Their number is $2^{O(C\Lambda)}$ by $\binom{a}{b}\le(ea/b)^b$, using $\binom{n+C-1}{C}$ for multisets and $\sum_{j\le 4C}\binom{2n}{j}$ as a bound for sets. For the small $h$ cases enumeration means testing each set of size at most $4C$. There are at most $\Lambda+1$ updates per search and at most $2^{\Lambda+1}$ nodes per binary tree. The local tests, threshold guesses and residual rounds add only polynomial factors. Each layer of a pool search has a common denominator that grows by at most a polynomial factor per update. The same holds along each branch of the binary search. The vector entries and schedule parameters use $O(\Lambda\log n)$ bits. Hypergeometric probabilities can be computed from binomial coefficients of $O(n)$ bits. The integer $\lfloor N^{1/16}\rfloor$ is obtained by comparing sixteenth powers with $N$. The algorithm need not evaluate the other real powers in the analysis.

To use polynomial space, enumerate the pools of each layer in turn and recompute each vector by depth-first recursion. A single expansion has one parent vector, and a restriction has at most $2C$. Thus recomputation adds a factor at most $(\Lambda+2)(2C)^\Lambda=2^{O(C\Lambda)}$ while requiring only a stack of $O(\Lambda)$ frames, each of polynomial size. The binary searches likewise use depth-first traversal.

For $L^2\le t\le n$, let $z=1+\lceil\log_2(n/t)\rceil$ and choose $C=\min\{\lfloor n/2\rfloor,\lceil 8t/z\rceil\}$. Then $C\ge\Lambda$ for large $n$ because $z\le L+1$. We have $\Lambda=\Theta(z)$. Indeed, when $n/t$ tends to infinity, $n/C$ is of order $(n/t)z$, while for bounded $n/t$ it is bounded above and at least two. Thus $C\Lambda=\Theta(t)$, yielding factor $O((n/t)^{1/4})$ in time $2^{O(t)}$ and polynomial space. This completes the proof of \Cref{thm:long}.

\section{The square-root budget}\label{sec:budget}

We now use the first step of the preceding algorithms on its own. When the minimum degree in the hidden set is high enough, one pair of neighborhoods suffices unless the hidden set is larger than the ambient degree bound. In the latter case, the budget itself bounds the minimum degree.

\begin{proof}[Proof of \Cref{thm:budget}]
Suppose first that $D>0$. Use $C=1$ in \Cref{lem:trim}, so $N=n$, $\Lambda=L$ and $r=(n/L)^{1/4}$. In the trimmed graph test every neighborhood indicator and run \Cref{lem:union} at $l=L$ for each $h>1$. If a set $H$ with $h\le k$ has minimum internal degree $d\ge K\rho r$, then for large $n$ we have $k\ge n^{1/5}$. Suppose first that $h\le\Delta$. By \Cref{eq:degree},
\[
 \gamma=\frac{d^2}{128\rho\sqrt{h\Delta}}\ge \frac{K^2}{128\sqrt{A_0}}.
\]
Choose $K$ so that $\gamma\ge4$. The second part of \Cref{lem:union} is impossible since a single vertex of $F$ covers at least $p$ neighbors. Therefore $h>\Delta$. For any $v\in H$, testing $\one_{\Ne(v)}$ against $H$ gives $d^2\le\rho h$ since $\Ne(v)$ contains at least $d$ vertices of $H$.

Thus the minimum degree of every induced subgraph on at most $k$ remaining vertices is bounded by $\max\{K\rho r,\sqrt{\rho k}\}$. Peeling and restoring the trimmed vertices give $B(\rho)=O(\rho r+\sqrt{\rho k})$ in \Cref{lem:collect}. Thus unless we get $\Omega(\rho k)$ edges, $D=\OPT/k\le b(\rho r+\sqrt{\rho k})$ for an absolute $b$. Let $x=\min\{D/r,D^2/k\}$ and choose $0<a<1$ with $b(a+\sqrt a)<1$. If $ax\ge1$, the trial $\rho=\lfloor ax\rfloor$ has $b(\rho r+\sqrt{\rho k})\le b(a+\sqrt a)D<D$ and hence returns $\Omega(kx)$ edges. Otherwise $x=O(1)$ and $x\le D$, so the endpoint candidate already gives $\Omega(kx)$ edges. Taking the better of this guarantee and $\Omega(\min\{\OPT,k\})$ gives the stated factor. Finally $\min\{D,k/D\}\le\sqrt k$. The algorithm tries all $\rho$ and therefore needs no estimate of $D$. If $D=0$ every feasible set is optimal.
\end{proof}

\section{The time needed under the clique promise}\label{sec:clique}

In this section logarithms are to base two. We use $N$ for the number of vertices given to a Densest $k$-Subgraph algorithm. We first prove \Cref{prop:clique} by the branching argument of \citet{fs}, with a variable degree threshold as suggested by \citet{man}. Then we prove \Cref{thm:clique}, which shows that the dependence on the approximation factor is conditionally tight for each fixed polynomial budget.

\begin{proof}[Proof of \Cref{prop:clique}]
We can assume $R$ is integral by rounding down, since $\lfloor R\rfloor\ge\sqrt R$ for $R\ge2$. Begin with $W=V$. Stop a branch if $|W|<k$ and consider $W$ as a candidate at equality. If $|W|>k$ and all degrees in $W$ are at least $(|W|-1)/R$, delete minimum-degree vertices down to $k$. Each deletion preserves or increases the fraction of possible edges present, so this gives the desired answer.

Otherwise pick any $v\in W$ with degree less than $(|W|-1)/R$ in $W$. Branch to $W\setminus\{v\}$ and to the closed neighborhood of $v$ in $W$. If $W$ contains a $k$-clique, at least one child retains it. The second child has size at most $1+(|W|-1)/R\le |W|/\sqrt R$ since $|W|\ge\sqrt R+1$. Thus a path has at most $1+2\log(N/k)/\log R$ second-child steps, including a possible last step below size $k$. Every step decreases the size, so the positions of these steps and the path length encode a node in a tree of depth at most $N$. Counting these encodings gives the claimed running time. Return the best candidate.
\end{proof}

For $R=2^{g(N)}$ as in \Cref{thm:clique}, eventually $R\le k$ and the exponent is $O_a(\log N/g(N))$.

\subsection{The lower bound}

The Strongish Planted Clique Hypothesis of \citet{mrs} posits that, for some $0<\delta<1/2$, no randomized algorithm running in time $s^{o(\log s)}$ accepts $G(s,1/2)$ with probability at most $1/3$ and accepts the same distribution with a clique planted on $\lceil s^\delta\rceil$ uniformly chosen vertices with probability at least $2/3$.

\begin{proof}[Proof of \Cref{thm:clique}]
We will choose a power of a graph on $s$ vertices so that the density gap exceeds $2^{g(N)}$, while the total running time remains $s^{o(\log s)}$.
\paragraph{The graph.}
Fix a rational $0<c<\min(a,\delta)$ and set $\lambda=(a-c)/(1-a)$. Given a base graph $G$ on $s$ vertices, use $L=\lceil\log s\rceil$ in this proof and put $r=3L$. Choose an integer $1\le t\le L$. Make $B=\lceil s^{\lambda t}\rceil$ copies of every length-$t$ word over $V(G)$, for a total of $N=Bs^t$ vertices. Repetitions in a word are allowed. Join distinct vertices with words $x,y$ if every pair $x_i,y_j$ with $x_i\ne y_j$ is an edge of $G$. The output is a simple graph computable in polynomial time in $N$. Since $a-(1-a)\lambda=c$, $2^{a-2}s^{ct}\le k/B\le s^{ct}$ for large $s$, using $N^a/2\le k\le N^a$ and $s^{\lambda t}\le B\le 2s^{\lambda t}$. If the base has a clique on $\lceil s^\delta\rceil$ vertices, all copies of words over its vertices form a clique of size at least $Bs^{\delta t}\ge k$.

\paragraph{Soundness.}
Suppose $G$ contains no $K_{r,r}$. Fix any $k$-set $Y$ in the output and put $d=2e(Y)/k^2$. Sample $b=\lceil32L/(ct)\rceil$ independent uniform vertices of $Y$ on each of two sides. The probability that all cross edges are present is at least $d^{b^2}$. Indeed, given the first side, the conditional probability is the $b$th power of its common-neighbor fraction in $Y$. The mean of this fraction equals the mean $b$th power of the normalized degrees $\deg_Y(v)/k$. Jensen's inequality applied twice gives the bound.

In any successful draw, one side uses at most $2r$ base symbols. Otherwise select $r$ distinct symbols from the first side and then $r$ distinct symbols from the second avoiding the first $r$. Every cross pair must be an edge of $G$, a contradiction. A side using at most $2r$ symbols has at most $s^{2r}(2r)^{bt} B^b$ realizations, by listing the symbols with padding, specifying each word position, and choosing copies. Thus $d^{b^2}\le 2s^{2r}(2r)^{bt}(B/k)^b$. For large $s$, uniformly in $t$, we have $\log(k/B)\ge 3ctL/4$ and $\log(2r)\le cL/8$. The logarithm of the right side is at most $1+6L^2-(5c/8)btL\le-13L^2$. Since $b\le33L/(ct)$, we obtain $d\le 2^{-c^2t^2/100}$. A uniform $G(s,1/2)$ contains $K_{r,r}$ with probability at most $s^{2r}2^{-r^2}\le 2^{-3L^2}$.

\paragraph{Choosing the power.}
Choose the first $t$ with $c^2t^2/100\ge g(N)+3$, computing $N$ separately for each candidate. For every fixed $0<\eta\le1$, $t=\lceil\eta L\rceil$ works for large $s$, since $\log N=O(L^2)$ and $g(N)=o(\log N)$. Thus the first successful $t$ exists and is $o(L)$. The search and construction take $N^{O(1)}=2^{o(L^2)}$ time since the sizes increase. Finitely many exceptional sizes have no effect on the asymptotic bounds.

For nondecreasing $g$, failure at $t-1$ gives $g(N)+3>c^2(t-1)^2/100$ when $t>1$. Hence $t^2=O_c(g(N))$ since $g(N)\ge1$. The proposed algorithm would run in time $2^{o((\log N)^2/g(N))}=2^{o(L^2)}$. For a polynomial-time algorithm this follows from $t=o(L)$ alone. Accept only a feasible answer with $d>2^{-g(N)-2}$. With a planted clique the promised approximation achieves $d\ge(1-1/k)2^{-g(N)}$ with probability at least $2/3$. In the random case, except on the biclique event, every answer has $d\le 2^{-g(N)-3}$. This contradicts SPCH.
\end{proof}

For every efficiently computable integer-valued factor $R(N)=N^{o(1)}$ with $R(N)\ge1$, take $g(N)=\max\{1,\lceil\log_2 R(N)\rceil\}$. Thus even without a monotonicity requirement, SPCH rules out every such polynomial-time guarantee on the stated budgets.

\section{Open questions}\label{sec:open}

At the square-root budget the upper and conditional lower bounds are closest, differing by a factor $O((\log n)^{3/4+\varepsilon})$. Is there a polynomial-time $o(n^{1/4})$ approximation at $k=\sqrt n$? In the Gaussian construction, thresholding the observations loses a Gaussian tail prefactor. In the algorithm, the term $\sqrt k$ arises when one neighborhood is too small to force a sufficiently dense subgraph by itself. An improvement at $k=\sqrt n$ would need to retain useful information about several small neighborhoods or replace this last step.

For general budgets, the two ways of combining guesses suggest different obstacles. The product of two continuations amplifies the progress made by earlier guesses, but each new stage still uses at least one fresh guess. At the fourth-root scale our proof pays for order $\log\log n$ such stages. The search with a shared pool, on the other hand, takes a maximum over many orders of the same guesses. Its analysis needs enough different guesses that the last one is identifiable from a typical walk. Can one obtain the amplification of the first procedure using only a constant-size pool?

\clearpage
\bibliographystyle{alphanaturl}
\bibliography{dks}

\clearpage
\section*{\centering Appendix}
\appendix
\setcounter{theorem}{0}
\renewcommand{\thetheorem}{A.\arabic{theorem}}
\renewcommand{\theHtheorem}{appendix.\arabic{theorem}}
\section{Learning from noisy ranges}\label{sec:ranges}

The next application gives a sample-complexity consequence of improving the fourth-root exponent. It does not use the Gaussian testing hypothesis or SPCH.

We revert to natural logarithms. Let $m\ge 2$, $n=m^2$ and $\rho=1/\sqrt m$. Choose a uniform $m$-element subset $S$ of $[n]=\{1,\ldots,n\}$ once. Each example consists of $X=(X_1,\ldots,X_n)$ with independent uniform entries in $[n]$, and one integer $Y$. With probability $\rho$ the example is reliable and $Y=R_S(X):=\max_{i\in S}X_i-\min_{i\in S}X_i$. Otherwise $Y$ is the range of $m$ fresh independent uniform draws from $[n]$. The learner sees neither the reliability flags nor the fresh draws. Examples are independent given $S$. In particular, the two kinds of reports have identical marginal laws.

\begin{theorem}\label{thm:reduction}
Fix a rational constant $0<\eta<1/2$ and let $1\le R=R(m)\le m^{1/2-\eta}$. Suppose a randomized polynomial-time algorithm, on every simple unweighted graph with $m^2$ vertices and budget $m$, returns $m$ vertices inducing at least $\mathrm{OPT}/R$ edges with probability at least $2/3$. Then a randomized polynomial-time learner recovers $S$ with probability $1-o(1)$ from $T\ge C_\eta m^{3/2}(R+\log m)$ examples, for a sufficiently large constant $C_\eta$. The learner need not know $R$.
\end{theorem}

For any fixed $0<\varepsilon<1/4$, a polynomial-time $O(n^{1/4-\varepsilon})$ approximation would therefore give exact recovery in polynomial time with $O(m^{2-2\varepsilon})$ examples. Indeed, take a rational $0<\eta<2\varepsilon$ and substitute $n=m^2$.

\subsection{An approximation would identify the active sensors}
Associate a graph to each example. Give it vertex set $[n]$ and join $i$ to $j$ when $|X_i-X_j|=Y>0$ and each of $X_i,X_j$ occurs just once in the entire array. The uniqueness condition bounds the degree by two. A reliable example has at most one edge inside $S$, which must join the two extremes. Call such an edge a signal edge. Call all other edges background edges, including every edge from an unreliable example. The distinction is used only for analysis. Throughout this subsection condition on any fixed $S$.

\begin{lemma}\label{lem:one}
An example supplies a signal edge with probability $\beta\rho$, where $\beta$ is bounded below by an absolute positive constant for large $m$. Conditional on its presence this edge is uniform among the $\binom m2$ pairs in $S$. Each fixed pair has probability $O(m^{-3})$ of being a background edge. Each fixed vertex has probability $O(1/m)$ of having a reading in $D(Y)=\{a\in[n]: a-Y\in[n]\ \text{or}\ a+Y\in[n]\}$.
\end{lemma}
\begin{proof}
With probability at least $1-\binom m2/n>1/2$ all active readings are distinct. Conditional on this, both extremes are avoided by all other sensors with probability $(1-2/n)^{n-m}$. Symmetry gives uniformity.

Write $R_\ell$ for the range of $\ell$ independent uniform readings. Then
\begin{equation}\label{eq:rangeTail}
\E[n-1-R_\ell]\le 2n/(\ell+1).
\end{equation}
Indeed, the expected minimum minus one equals $\sum_{u=1}^{n-1}(1-u/n)^\ell\le n/(\ell+1)$ by integral comparison, and the upper shortfall has the same mean. For any vertex $i$, $Y$ dominates a range $R_{m-1}$ independent of $X_i$, by omitting $i$ from the active set if necessary or taking $m-1$ of the fresh draws. Since $D(y)$ shrinks with $y$ and $|D(y)|\le2(n-y)$, the last claim follows. For a background edge there is an endpoint whose reading is independent of the response and all other readings, either an inactive endpoint or, for an unreliable example, any endpoint. The other endpoint must lie in $D(Y)$, and there are at most two values for the independent reading. This gives $O(1/(mn))$ as claimed.
\end{proof}

\begin{lemma}\label{lem:uniform}
For any fixed $0<\xi<1/2$ and $m^{3/2}\le M\le m^{2-\xi}$ independent examples, with probability $1-o(1)$ the following bounds hold simultaneously, counting repeated edges with multiplicity.
\begin{enumerate}
\item Every set of at most $m$ vertices spans $O_\xi(m)$ background edges.
\item Every $A\subseteq S$ spans at most $4M\rho(|A|/m)^2+4m$ signal edges.
\end{enumerate}
\end{lemma}
\begin{proof}
The expected number of edges inside $S$ from unreliable examples is $O(m^{1-\xi})$ by \Cref{lem:one}, so Markov's inequality bounds this count by $m$ with probability $1-o(1)$. It remains to control edges incident to inactive vertices.

With probability $1-o(1)$ every vertex is in $D(Y)$ in at most $C_0 M/m$ examples for a sufficiently large absolute $C_0$, by \Cref{lem:one}, a Chernoff bound and a union bound. Here and below membership refers to the vertex's reading. Fix disjoint sets $A,B$ of size at most $m$ with $A\cap S=\varnothing$. Reveal all responses and all readings outside $A$. Suppose the preceding bound on occurrences holds for every vertex in $B$. For each example and $i\in A$, count the vertices in $B$ whose readings occur once within $B$ and differ from $X_i$ by $Y>0$ in absolute value. This upper bounds the actual number of neighbors in $B$. These counts are conditionally independent and in $[0,2]$. Their sum $Z$ has conditional mean at most
\[
\frac{2|A|}{n}\sum_{j\in B} C_0 M/m\le 2 C_0 m^{1-\xi} .
\]
Put $s=m^{\xi/2}$. By convexity, $s^{z/2}\le1+(s-1)z/2$ on $[0,2]$, so $\E[s^{Z/2}]\le \exp(C_0 m^{1-\xi/2})$ conditionally. The probability of $Z>40m/\xi$ together with the bound on occurrences for $B$ is at most $\exp(C_0m^{1-\xi/2})m^{-10m}$. There are at most $(n+1)^{2m}$ choices of $A,B$. The union bound therefore applies, without conditioning on the readings in $A$. In any set of size at most $m$, independently send each inactive vertex to $A$ or $B$ with equal probability and each active vertex to $B$. Each edge with an inactive endpoint crosses with probability $1/2$, so some such cut captures at least half the edges in question.

For fixed $A\subseteq S$, the number $W$ of signal edges in $A$ has mean at most $\mu=M\rho(|A|/m)^2$ by uniformity and is a sum of independent indicators. Since $\E 2^W\le e^\mu$, the probability of exceeding $4\mu+4m$ is at most $2^{-4m}$. Take a union bound over $2^m$ choices.
\end{proof}

\begin{proof}[Proof of \Cref{thm:reduction}]
Put $\xi=\eta/2$ and take three disjoint batches of $M=\min\{\lfloor T/3\rfloor,\lfloor m^{2-\xi}\rfloor\}$ examples each. For any sufficiently large fixed $K$ we may choose $C_\eta$ so that $M\ge K m^{3/2}(R+\log m)$ for all large $m$, since $R\le m^{1/2-\eta}$. The algorithm uses only $\eta,m,T$ to set the batch size.

Form the simple union of the graphs in the first batch. With probability $1-o(1)$ there are at least $c_0 M\rho$ signal edges even after removing repetitions, for an absolute $c_0>0$. Indeed, the count before removing repetitions is binomial with mean $M\beta\rho$, and the expected number of colliding pairs of signal edges is at most $\binom M2\rho^2/\binom m2=o(M\rho)$. Apply a Chernoff bound and Markov's inequality.

Run the approximation independently $\lceil\log_2 m\rceil$ times, retaining the best feasible answer $B$ and using an arbitrary feasible fallback. With probability $1-o(1)$ it spans at least $c_0M\rho/R$ edges. For $r=|B\cap S|$, \Cref{lem:uniform} therefore gives $c_0 M\rho/R\ \le\ 4M\rho(r/m)^2+O_\xi(m)$. Since $M\rho/R\ge K m$, we may choose $K$ sufficiently large that the error is at most half the left side. This yields $r\ge c_1m/\sqrt R$ for an absolute $c_1>0$.

\paragraph{Two rounds of voting.}
Given a list $B$ of size $m$, count for each vertex $i$ the examples in a fresh batch in which $i$ has a neighbor in $B$. Keep the vertices with at least $h=\lceil4/\xi\rceil$ votes, padding or trimming to size $m$ arbitrarily. Conditional on $B,S$, each vote count is a sum of independent indicators. For $i\notin S$ its mean is $O(M/m^2)=O(m^{-\xi})$ by \Cref{lem:one}. Thus the probability of $h$ or more votes is at most $O(m^{-\xi h})$ by a union bound over $h$ examples. With probability $1-o(1)$ no inactive vertex meets the threshold.

For $i\in S$ the mean is at least $M\beta\rho(r-1)/\binom m2$ by counting just signal edges. For the first vote, on the second batch, this is $\Omega(K(R+\log m)/\sqrt R)=\Omega(K\sqrt{\log m})$. A Chernoff bound gives failure probability $o(1)$ for each active vertex, so Markov's inequality shows that the new list contains at least $m/2$ active vertices with probability $1-o(1)$. For the second vote, on the third batch, the mean at every active vertex is now $\Omega(K\log m)$. Choosing $K$ large enough makes the lower tail below $h$ at most $m^{-3}$ per active vertex. A union bound proves exact recovery. Building the graphs, running the approximation and counting votes all take polynomial time.
\end{proof}

\subsection{Sample complexity with and without a time bound}
\begin{theorem}\label{thm:complexity}
Exact recovery with success probability $2/3$ requires $\Omega(m^{3/2}\log m)$ examples. Exhaustive search succeeds with probability $1-o(1)$ using $O(m^{3/2}\log m)$ examples. A deterministic polynomial-time learner succeeds with probability $1-o(1)$ using $O(m^2)$ examples.
\end{theorem}
\begin{proof}
\emph{Necessity.}
Generate each integer reading by rounding up $n$ times a uniform real in $(0,1)$. Give the learner all the underlying reals, all reliability flags, and the identities of the minimum and maximum active sensors in the continuous readings for every reliable example. If there are at most $m^{3/2}\log(m)/4$ examples, with probability $1-o(1)$ at most $b_0=m\log(m)/3$ are reliable, by a binomial tail bound.

Condition on the locations of the $b\le b_0$ reliable examples and on $S$. The number of active sensors never revealed as either extreme has mean $m(1-2/m)^b\ge m^{1/3-o(1)}$. The indicators have nonpositive covariance because two fixed active sensors are both missed in one trial with probability $(m-2)(m-3)/(m(m-1))\le (1-2/m)^2$. Thus with probability $1-o(1)$ some active sensor is never revealed.

An inactive sensor is eligible to replace such a sensor if it lies strictly between the active extremes in all reliable examples. Its probability of eligibility is $p^b$ for $p=(m-1)/(m+1)$ by uniform ranks. Two inactive sensors are both eligible with probability $p_2^b$ for $p_2=m(m-1)/((m+1)(m+2))$. The expected number eligible is $(n-m)p^b\ge m^{4/3-o(1)}$ and $(p_2/p^2)^b=1+o(1)$. The second moment method shows that this number diverges in probability. Given the extra information, all sets containing the revealed extremes and satisfying the interval constraints have equal posterior probability. Indeed the reliable reports are determined by the revealed extremes, and the remaining reports are independent of the set. The possible replacements give a diverging number of such sets, so even the augmented learner has success probability $o(1)$.

\paragraph{Exhaustive search.}
Score each $m$-set by the number of examples in which it contains at least one edge. Fix an alternative $A$ with $d=|S\setminus A|>0$. A signal edge touches $S\setminus A$ with probability at least $\beta\rho d/m$ per example, by \Cref{lem:one}. The probability that any edge inside $A$ touches $A\setminus S$ is $O(dm/m^3)=O(d/m^2)$, which is $o(\rho d/m)$. Pointwise, the score difference in favor of $S$ is at least the count of the first event minus the count of the second. Indeed a reliable example has at most one edge inside $S$, and an advantage for $A$ requires an edge touching $A\setminus S$. For $T$ examples, Chernoff bounds applied separately at $T\beta\rho d/(2m)$ bound the probability of a tie or loss by $2\exp(-\Omega(T\rho d/m))$. There are at most $m^{3d}$ alternatives at distance $d$. A union bound suffices for $T$ a large enough constant times $m^{3/2}\log m$.

\paragraph{Efficient recovery.}
We first find a list containing at least half the active sensors and then repeatedly halve the list size. Every round scores \emph{all} sensors, so a sensor missed earlier can reenter. Condition on $S$ throughout. Use a fresh batch of $M$ examples in each round and rank by the average of a per-example score $Z_i\in[0,2]$. All ties are broken by index.

For the initial list take $Z_i=\one[X_i\le m/4,\ Y\ge n-m]$. The marginal probability of $Y\ge n-m$ is at most
\[
1-2(1-m/n)^m+(1-2m/n)^m\longrightarrow (1-e^{-1})^2<0.41,
\]
since the sample of $m$ readings must hit both the bottom and the top $m$ values. For an inactive sensor the report is independent of $X_i$. For an active sensor, given $X_i\le m/4$ and reliability, it suffices that another active sensor hits the top $\lfloor 3m/4\rfloor$ values. The probability of this tends to $1-e^{-3/4}>0.52$. Thus the active and inactive means differ by $\Omega(\rho/m)$, and each is $O(1/m)$.

For a later round, condition on a previous list $B$ of size $\lfloor qn\rfloor$ with $r=|B\cap S|\ge m/2$. Use the number of neighbors of $i$ in $B$ as $Z_i$. In an unreliable example each pair has the same edge probability $u=O(m^{-3})$. In a reliable example the edge probabilities are $O(m^{-3})$ for pairs touching an inactive sensor, and $\beta/\binom m2$ for pairs inside $S$, by the proof of \Cref{lem:one}. Hence all inactive means are at most $(1-\rho)|B|u+O(\rho q/m)$ and all active means are at least $(1-\rho)(|B|-1)u+\rho(r-1)\beta/\binom m2$. For $q\le q_0$ with $q_0>0$ a sufficiently small absolute dyadic constant, the gap is $\Omega(m^{-3/2})$ and all means are $O(q/m+m^{-3/2})$.

\paragraph{Controlling the number of errors.}
Choose a constant $a>0$ so that the gap in either round is at least $4a m^{-3/2}$. Put $U_i=m^{3/2}(\overline Z_i-\E Z_i)$, where the bar denotes the batch average. A sensor is bad if $|U_i|\ge a$. All active sensors that are not bad outrank every inactive sensor that is not bad. Use $q=1$ for the initial round. Boundedness gives $\Var(Z_i)\le 2\E Z_i$, so Bernstein's inequality implies
\begin{equation}\label{eq:screen}
\Pr(|U_i|\ge a/2)\le 2\exp\left(-c_2 M/(q m^2+m^{3/2})\right)
\end{equation}
for an absolute $c_2>0$.

For fixed $q>0$ and $M=\Theta(m^2)$ we need concentration of the fractions of bad sensors. Let $g$ be zero for $|x|\le a/2$, one for $|x|\ge a$, and linear in between. For $i\ne j$,
\[
\E[Z_i Z_j]=O(1/m^2),\qquad
|\operatorname{Cov}(g(U_i),g(U_j))|=O(m/M).
\]
The first assertion holds immediately for the initial test. For the other test both readings must lie in $D(Y)$. For $m\ge3$, use a range $R_{m-2}\le Y$ independent of both readings, omitting both indices as needed. We have $\E(n-R_{m-2})^2=O(m^2)$, since each end gap has tail at most $\exp(-(m-2)t/n)$ at integer $t$ and the second moment is the sum of these tails weighted by $2t-1$ for $t\ge1$. Thus the probability of both readings lying in $D(Y)$ is at most $4\E(n-R_{m-2})^2/n^2=O(1/m^2)$.

For the covariance, replace the joint law of the two scores in each example by the product of their marginals, one example at a time. Condition on the two sensors' scores in all other examples. In the change of the expected product $g(U_i)g(U_j)$ we may subtract from each factor its value with this example's score set to zero, since the marginals are unchanged. By the Lipschitz bound $2/a$ for $g$, the absolute change is at most
\[
(2m^{3/2}/(aM))^2\big(\E[Z_iZ_j]+\E Z_i\,\E Z_j\big)=O(m/M^2).
\]
After $M$ replacements the factors are independent, giving the stated covariance. On either class of sensors the average of $g(U_i)$ therefore has variance $O(1/m+m/M)$. Its expectation is bounded by~\Cref{eq:screen}, and the fraction of bad sensors is bounded by that average.

\paragraph{Batch sizes.}
Let $q_j=q_0 2^{-j}$ and take $J$ least with $q_J\le m^{-1/2}$. Use $C_3m^2$ initial examples and retain the first $\lfloor q_0 n\rfloor$ sensors. At each round $0\le j\le J$ use the previous list of size $\lfloor q_j n\rfloor$ and
\[
M_j=\left\lceil C_3(j+1)(q_j m^2+m^{3/2})\right\rceil
\]
fresh examples. Retain the first $\lfloor q_{j+1} n\rfloor$ if $j<J$, and return the first $m$ if $j=J$. For a sufficiently large integer $C_3$,~\Cref{eq:screen} is below $q_0/16$ initially, below $q_{j+1}2^{-j-5}$ for $j<J$, and below $n^{-2}$ for $j=J$ since $J=\Theta(\log m)$.

For an intermediate output list of size $\lfloor q' n\rfloor$, it suffices that fewer than half the active sensors and fewer than a $q'/2$ fraction of the inactive sensors are bad. Indeed $q'n\gg m$, so every good active sensor fits in the list. Initially and for each fixed $j$, conditional on previous successes, these two conditions hold with probability $1-o(1)$ by the variance bound and Chebyshev's inequality. For all $j<J$ the conditional failure probability is also at most $2^{-j}$ by Markov's inequality and~\Cref{eq:screen}. Summing first over any fixed number of rounds and then bounding the remaining tail by a geometric series proves that all intermediate lists succeed with probability $1-o(1)$. The final round has no bad sensor with probability $1-o(1)$ by the union bound. Finally, $\sum_{j\le J}(j+1)q_j=O(1)$ and $m^{3/2}(J+1)^2=o(m^2)$, giving the claimed sample bound.
\end{proof}

\subsection{Correlation between two candidate sets}
Let $Q$ be the law of an example with an independent report drawn from the correct marginal. Write $P_S$ for the law of an example conditional on the active set. Use $Q$ also for independent copies when the count is clear. For $p_y=\Pr(R_m=y)$ put $h_S(X,Y)=\frac{\one[R_S(X)=Y]}{p_Y}-1$. A reliable observation has density $1+h_S$ relative to $Q$, and $P_S$ has density $1+\rho h_S$.

\begin{lemma}\label{lem:overlap}
For two $m$-sets $S,S'$ with $j=|S\cap S'|$, put $\kappa(j)=\E_Q[h_S h_{S'}]$. Then $\kappa(0)=0$, $0\le\kappa(j)\le n$ for all $j$, and $\kappa(j)\le C j^2/m$ for $1\le j\le m/2$, with an absolute $C$.
\end{lemma}
\begin{proof}
Write $f_{y,j}$ for the conditional probability that $m$ independent readings have range $y$, given the first $j$ readings. Independence outside the common coordinates gives
\begin{equation}\label{eq:kernel}
\kappa(j)=\sum_{y=0}^{n-1}\frac{\Var(f_{y,j})}{p_y}.
\end{equation}
This gives the first two assertions since $0\le f_{y,j}\le1$ and $\E f_{y,j}=p_y$. For $s=\lfloor m/2\rfloor$, we have $f_{y,s}\le\Pr(R_{m-s}\le y)$, so
\[
\kappa(s)\le\sum_y\Pr(R_{m-s}\le y)=\E[n-R_{m-s}]=O(m)
\]
by~\Cref{eq:rangeTail}.

We next show $\kappa(1)=O(1/m)$. For $y<n/2$ the contribution is negligible since $f_{y,1}\le\Pr(R_{m-1}\le y)\le n((y+1)/n)^{m-1}$ by taking a union over intervals. For $y\ge n/2$ let $q_y=\Pr(R_{m-1}=y)$ and decompose $f_{y,1}(a)=q_y\theta_y(a)+b_y(a)$. Here $\theta_y(a)$ is the probability that $a$ lies in the closed interval spanned by the remaining readings, conditional on their range being $y$, with $\theta_y(a)=(y+1)/n$ if $q_y=0$. The term $b_y(a)$ is the probability, given the first reading $a$, that the final range is $y$ and $a$ is a strict extreme. For uniform $a$, $\E\theta_y=(y+1)/n$, and hence $p_y\ge q_y/2$. Thus
\[
\sum_{y\ge n/2}\frac{q_y^2\Var(\theta_y)}{p_y}\le
2\sum_{y\ge n/2}q_y(1-(y+1)/n)=O(1/m)
\]
by~\Cref{eq:rangeTail}, since $\Var(\theta_y)\le\E(1-\theta_y)^2\le\E(1-\theta_y)$. Further, $\E b_y\le 2p_y/m$ by symmetry, and $\sup_a b_y(a)\le 2(m-1)((y+1)/n)^{m-2}/n$ by choosing the opposite extreme and requiring all other readings to lie in the resulting interval. The latter bounds sum to $O(1)$ by integral comparison. Hence $\sum_{y\ge n/2}\Var(b_y)/p_y\le (2/m)\sum_{y\ge n/2}\sup_a b_y(a)=O(1/m)$. Using $\Var(U+V)\le 2\Var(U)+2\Var(V)$ proves the claim for one shared reading.

Finally expand each range indicator in a product orthonormal basis of the $m$ readings with the constant function in every single-coordinate basis. Conditioning preserves exactly those terms supported within the revealed coordinates. By symmetry the squared mass on each nonempty subset depends only on its size. Summing as in~\Cref{eq:kernel} therefore gives $\kappa(j)=\sum_{d=1}^j\binom jd a_d$ for some $a_d\ge0$. For $2\le j\le s$ this implies
\[
\kappa(j)\le j\kappa(1)+\frac{j(j-1)}{s(s-1)}\kappa(s)=O(j^2/m).
\]
\end{proof}

\subsection{Statistical queries on blocks of examples}
A statistical query of size $b$ specifies any function $f$ from $b$ examples to $[0,1]$. For a fixed data law $D$ put $p=\E_{D^{\otimes b}} f$. The oracle may give any answer within $\max\{b/T,\sqrt{p(1-p)b/T}\}$ of $p$. This is the variance-sensitive statistical query oracle of \citet{sq} on the product distribution with effective sample size $T/b$ per query. In particular, this model does not give the algorithm the raw sample.

\begin{theorem}\label{thm:sq}
There are absolute constants $c_3,c_4>0$ such that for $m^{3/2}\le T\le c_3m^2$, even with adaptive queries of sizes $1\le b\le m/8$, distinguishing $D=P_S$ for a uniform $S$ from $D=Q$ with both errors at most $1/3$, or recovering $S$ with probability at least $2/3$, requires at least $m^{c_4m/\sqrt T}$ queries. The algorithm must succeed for all valid answers. In particular, the smallest order of $T$ allowing exact recovery with polynomially many queries is $\Theta(m^2)$.
\end{theorem}
\begin{proof}
We first bound the overlap of two sets drawn independently from any family $\mathcal A$ of uniform mass $\alpha\ge m^{-a}$, where $a\ge0$. Write $\nu$ for the uniform law on $\mathcal A$, $u_i=\Pr_\nu[i\in S]$ and $W=\sum_i u_i^2$. For $t=\log m$, Jensen's inequality followed by expansion under the unrestricted uniform law gives
\[
e^{tW}\le \E_\nu e^{t\sum_{i\in S}u_i}
\le \alpha^{-1}\prod_{i=1}^n\left(1+\frac{e^{tu_i}-1}{m}\right)
\le \exp(a\log m+t+W).
\]
Indeed a specified $j$-set is contained in an unrestricted uniform $S$ with probability at most $m^{-j}$. Also $e^{tx}-1\le tx+(e^t-1-t)x^2$ for $0\le x\le1$ by the power series, and $\sum_i u_i=m$. Hence $W\le2(a+1)$ for large $m$.

Let $u_{ij}=\Pr_\nu[i,j\in S]$, including $u_{ii}=u_i$. If $u_i\ge m^{-2}$, the subfamily containing $i$ has mass at least $m^{-a-2}$, so the same argument gives $\sum_j u_{ij}^2\le 2(a+3)u_i^2$. For smaller $u_i$, $\sum_j u_{ij}^2\le u_i\sum_j u_{ij}=m u_i^2\le u_i/m$. Thus two independent draws from $\nu$ have intersection size $J$ with
\begin{equation}\label{eq:second}
\E_{\nu\otimes\nu} J^2=\sum_{i,j}u_{ij}^2\le 4(a+3)(a+1)+1 .
\end{equation}

We show that returning the exact null mean is valid except for a fraction at most $2m^{-c_5 m/\sqrt T}$ of active sets, for an absolute $c_5>0$. Write $q=\E_{Q^{\otimes b}} f$ and $\eta=b/T$. It suffices that $|p-q|\le\sqrt{q(1-q)\eta}/4$. Indeed, if $|p-q|>\eta$ and this inequality holds, then $p(1-p)\ge q(1-q)-|p-q|\ge(15/16)q(1-q)$, using $q(1-q)\ge16|p-q|^2/\eta$. If the variance of $f$ under the null vanishes, it is constant on the full support and the claim holds. Otherwise, center it at $q$ and divide by its null standard deviation, obtaining $g$ of unit norm. Since $\Var_Q(f)\le q(1-q)$, it suffices to bound the mass of sets with $|\E_{P_S^{\otimes b}}g|>\tau=\sqrt\eta/4$.

Let $\mathcal A$ consist of sets with $\E_{P_S^{\otimes b}}g>\tau$ and let $\alpha=\Pr[S\in\mathcal A]$. If $\alpha>0$, Cauchy--Schwarz against the average density minus one gives
\[
\tau^2\le
\E\left[(1+\rho^2\kappa(J))^b-1\ \middle|\ S,S'\in\mathcal A\right],
\]
since the inner product of two likelihood ratios factors over the $b$ independent examples. Write $J=|S\cap S'|$ as before. Set $a=c_5m/\sqrt T$ for a small absolute $c_5>0$ and suppose $\alpha\ge m^{-a}$. For $J\le \sqrt m$, the integrand is at most $\exp(CbJ^2/m^2)-1\le C_6 bJ^2/m^2$ for an absolute $C_6$, since $b\le m/8$. By~\Cref{eq:second}, its contribution to the conditional expectation is at most $C_6 b(4(a+3)(a+1)+1)/m^2$. Take $c_5$ small enough and then $c_3\le c_5^2$ so that $a\ge1$ and this bound is at most $b/(32T)=\tau^2/2$.
For each fixed $S$ the bound $\Pr[J\ge j\mid S]\le1/j!$ holds when $S'$ is unrestricted. Conditioning $S'$ to lie in $\mathcal A$ increases this by at most $1/\alpha$. Thus the remaining contribution is at most
\[
m^a\left(\sum_{\sqrt m<j\le m/2}\frac{\exp(Cbj^2/m^2)}{j!}
+\frac{(1+m)^b}{\lfloor m/2\rfloor!}\right)=o(m^{-2}).
\]
Indeed $a\le c_5 m^{1/4}$, the exponential in the sum is at most $\exp(Cj)$, and $b\le m/8$. This contradicts the lower bound $\tau^2$. Applying the same argument to $-g$ proves that the exact null answer can fail to be valid for at most a $2m^{-a}$ fraction of sets.

For each fixed random tape, follow the transcript of exact null answers. A union bound shows that for fewer than $m^{a/2}$ queries this transcript is valid for all but an $o(1)$ fraction of sets. A planted oracle can answer by the null mean whenever valid and otherwise by the true mean. Averaging over the tape shows that the two transcripts coincide with probability $1-o(1)$ under this coupling. The null transcript is independent of $S$, proving both lower bounds with $c_4=c_5/2$. Smaller $T$ only weakens the oracle.

For the upper bound, use one query of size one per sensor, namely the initial score in \Cref{thm:complexity}. Its mean is $O(1/m)$ and the active and inactive means differ by $\Omega(m^{-3/2})$. For $T$ a sufficiently large constant times $m^2$ the allowed error is less than half the gap for both types. Returning the $m$ highest answers recovers the set exactly.
\end{proof}

\paragraph{Consequence for unrestricted computation.}
Together, \Cref{thm:reduction,thm:sq} give an unconditional implication. Any polynomial-time $O(n^{1/4-\varepsilon})$ approximation, with fixed $0<\varepsilon<1/4$, yields a polynomial-time learner from $T=\Theta(m^{2-2\varepsilon})$ raw examples for a problem requiring $m^{\Omega(m^\varepsilon)}$ statistical queries at sample parameter $T$. Whether such a separation holds for learning from noisy ranges remains open.

\end{document}